\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.85in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,url}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The two-eigenvalue Grassmannian threefold for the rational Diophantine septuple problem},
  pdfauthor={Jing Qian}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newtheorem{example}[lemma]{Example}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAsp}{\mathbb{A}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Br}{\operatorname{Br}}

\newcommand{\adj}{\operatorname{adj}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\iu}{\mathrm{i}}
\newcommand{\Zopen}{Z^\circ}
\newcommand{\Qpt}{Q_{\mathrm{pt}}}
\newcommand{\Tbar}{\overline{T}}

\title{\LARGE The two-eigenvalue Grassmannian threefold for the\\
rational Diophantine septuple problem}
\author{Jing Qian\thanks{\raggedright ORCID: \texttt{0009-0009-2961-3648}. 2020 Mathematics Subject Classification: Primary 11D09; Secondary 14G05, 14J30, 14H30. Code and exact symbolic verification scripts: \url{https://github.com/Civitasmass/diophantine-septuple-geometry} (tag \texttt{v1.0}).}\\
\normalsize Independent Researcher}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
We study symmetric matrices whose diagonal entries form a candidate rational Diophantine septuple and whose off-diagonal entries witness the pairwise square conditions. Among orders four through nine, the trace and minor constraints allow a rational two-eigenvalue spectrum only in order seven, up to sign. The corresponding open locus in the Grassmannian of three-planes in seven dimensions is a geometrically irreducible threefold of general type. We describe it by an explicit family of septic polynomials and characterize its rational points using seven distinct abscissas on a family of curves of generic genus three. The open locus has points over every completion of the rational numbers. We determine the monodromy of the ordered and signed covers and prove that each rational coordinate line has only finitely many specializations with seven distinct nonzero rational roots. The existence of a rational interior point and the general septuple problem remain open.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

A \emph{rational Diophantine $n$-tuple} is a set $\{a_1,\dots,a_n\}\subset\QQ^\times$ of $n$ distinct nonzero rational numbers such that $1+a_ia_j\in(\QQ^\times)^2$ for all $1\le i<j\le n$. For positive integers, finiteness of Diophantine quintuples was proved by Dujella \cite{Dujella2004} and nonexistence by He, Togb\'e, and Ziegler \cite{HTZ2019}. Over $\QQ$, infinitely many rational Diophantine sextuples exist: Gibbs discovered the first examples in 1999 (published in \cite{Gibbs2006}), Dujella, Kazalicki, Miki\'c, and Szikszai \cite{DKMS2017} constructed infinite families via elliptic curves attached to Diophantine triples, and Dujella, Kazalicki, and Petri\v{c}evi\'c \cite{DKP2019} obtained infinite families with square denominators (see also \cite{Stoll2019,Dujella2024}). Whether a rational Diophantine septuple exists remains open.

To move beyond classical regular-subtuple loci, recent notes \cite{rStation75,rStation120,rStation121,rStation155,rStation171,rStation239} recast Diophantine $n$-tuples through symmetric \emph{witness frames}: symmetric matrices $H\in\Sym_n(\QQ)$ with diagonal $H_{ii}=a_i$ and nonzero off-diagonal entries satisfying $H_{ij}^2=1+a_ia_j$, equivalently $\det H[\{i,j\}]=-1$ for all $i<j$. In particular, \cite[Theorem~1]{rStation121} proved the real inertia bound $n\le pq+2$ for a witness frame of nonzero inertia $(p,q)$, forcing $\rank(H)\ge 5$ for every real Diophantine septuple, and \cite{rStation171} showed local solubility of the rank-$5$ stratum over $\RR$ and over $\QQ_p$ for $p\le 3000$. Separately, birational geometry of the ambient Diophantine $m$-tuple varieties $X_m$, graph varieties $X_G$, and regular-quadruple or Gibbs sextuple moduli has been investigated in \cite{rStation151,rStation240,rStation244}, proving general type for $X_m$ ($m\ge 5$) and several structured strata.

In this paper we introduce and study the \emph{two-eigenvalue} locus inside seven-by-seven witness frames, where $H$ satisfies a quadratic minimal polynomial. Among orders $4\le n\le 9$, this trace-and-minor compatibility condition admits a unique rational eigenvalue pair (up to sign), occurring at $n=7$; the corresponding open locus in the Grassmannian $\Gr(3,7)$ is a geometrically irreducible threefold that is generically completely non-regular, compresses all $21$ pairwise square equations into a single explicit polynomial identity, is everywhere locally soluble, and yet has maximal Kodaira dimension.

Throughout the paper, all varieties are over characteristic zero; geometric statements refer to base change to an algebraic closure $\Qbar$ (or $\CC$), while square classes are taken over a specified ground field. Write $J_n=\one_n\one_n^T$ for the $n\times n$ all-ones matrix, and $H(P)=2I_7-5P$ for $P\in\Sym_7$. Let $\mathcal{W}$ be the signed ambient locus of symmetric $7\times 7$ matrices $H$ satisfying $a_ia_j-H_{ij}^2=-1$ for all $i<j$ (allowing repeated or zero diagonals in closures), let $\Zopen$ be the open locus of symmetric rank-$3$ idempotents $P$ (in the nondegenerate Grassmannian chart of $\Gr(3,7)$) for which $H(P)$ has distinct nonzero diagonal entries $a_i$ and nonzero off-diagonal entries $H_{ij}$ satisfying $H_{ij}^2=1+a_ia_j$, and let $Z=Z_{3,7}$ denote the reduced Zariski closure of $\Zopen$ in that nondegenerate chart.

\begin{theorem}[Spectral uniqueness, geometry, sign dichotomy, and generic non-regularity]\label{thm:spectral}
\leavevmode
\begin{enumerate}
\item[(a)] Let $n\ge 4$ and let $H\in\Sym_n$ be a witness frame with at least two distinct diagonal entries and quadratic minimal polynomial $(H-\mu_1 I_n)(H-\mu_2 I_n)=0$ of eigenvalue multiplicities $(p,q)$ ($p+q=n$, $p\ge q\ge 2$, $\mu_1>0$). Then $\mu_1\mu_2=-(n-1)$ and $\mu_1^2=(n-1)(q-1)/(p-1)$. Across $4\le n\le 9$, the only compatible rational eigenvalue pair (up to $H\mapsto -H$) is $n=7$, $(p,q)=(4,3)$, $\mu_1=2$, $\mu_2=-3$, giving $H=H(P)=2I_7-5P$ with $P^2=P=P^T$, $\tr(P)=3$, and $\sum_{i=1}^7 a_i=-1$. The first higher compatible rational eigenvalue pair occurs at $n=10$ with $(p,q)=(5,5)$ and $\mu=\pm 3$.
\item[(b)] In normalized squared Pl\"ucker coordinates $x_C=p_C^2/\det(V^TV)$ on the nondegenerate chart of $\Gr(3,7)$, the $21$ principal-minor equations take the linear Johnson-scheme form
\[
  3\sum_{|C\cap\{i,j\}|=2} x_C \;+\; 2\sum_{|C\cap\{i,j\}|=0} x_C \;=\; 1 \qquad (1\le i<j\le 7),
\]
whose uncentered coefficient matrix $A$ has rank~$15$ and satisfies $B_*A=6\one_{7\times 35}$ for the vertex-edge incidence matrix $B_*$. After subtracting $\sum_C x_C=1$ from each equation, the homogeneous coefficient matrix $J_*=A-\one_{21\times 35}$ has rank~$14$, satisfies $B_*J_*=0$, and has image the $14$-dimensional $S_7$-irreducible module $V_2=(5,2)$, with orthogonal projector $J_*J_*^T/75$ on the edge side (and $J_*^TJ_*/75$ on the triple side). Nevertheless, $\Zopen$ is geometrically irreducible of dimension~$3$ (compared with the formal count $12-14=-2$).
\item[(c)] \emph{(Exact real threshold dichotomy.)} At every real point $H\in Z(\RR)$:
\begin{itemize}
\item if no diagonal entry equals $3/4$, then \emph{exactly one} entry satisfies $a_i>3/4$ and the other six satisfy $a_i<3/4$;
\item if some entry equals $3/4$, then no entry exceeds $3/4$, and between $2$ and $4$ entries equal $3/4$.
\end{itemize}
In particular, every real point of $Z(\RR)$ with distinct diagonal entries has no entry equal to $3/4$ and exactly one entry strictly greater than $3/4$.
\item[(d)] \emph{(Simultaneous generic non-regularity.)} On a nonempty Zariski-open subset of $Z$, all $35$ quadruples have $R_4\ne 0$, all $21$ quintuples have $R_5\ne 0$, and all $35$ principal $4\times 4$ blocks satisfy $\det(H_4)\notin\{0,1\}$.
\end{enumerate}
\end{theorem}

Setting $U_i=4a_i$ and introducing three affine parameters $(c,t,R)$ (always ordered as $(c,t,R)$ throughout), define
\begin{equation}\label{eq:master-polys}
\begin{aligned}
  A_R(U) &= 512(U+3)^2-RU, &
  B_t(U) &= tU^3-512U+1024,\\
  Q_c(U) &= 2U^4+4U^3+cU^2+16U+192, &
  F(U;c,t,R) &= \frac{128\,Q_c(U)^2-A_R(U)B_t(U)}{512\,U}.
\end{aligned}
\end{equation}
Since $128\cdot 192^2-512\cdot 9\cdot 1024=0$, $F$ is a monic degree-$7$ polynomial in $U$ with $F(0)=2R$; we also put $F_6(U;c,t)=F(U;c,t,0)/U$. Let $\Tbar\to\AAsp^3_{c,t,R}$ denote the finite ordered-root scheme defined by matching the coefficients of $\prod_{i=1}^7(U-U_i)=F(U;c,t,R)$, let $T\subset\Tbar$ be the open locus of distinct roots, and let $T_0\subset\Tbar_0$ be the analogous six-root covers for $F_6$ over $\AAsp^2_{c,t}$.

\begin{theorem}[Master identity, principal-triple reconstruction, and arithmetic equivalence]\label{thm:master}
\leavevmode
\begin{enumerate}
\item[(a)] Every point of $\Zopen$ has scaled diagonal polynomial $F(U;c,t,R)$ for unique $(c,t,R)$, with $\prod_{i=1}^7 a_i=-R/8192$. Conversely, for any field $k$ of characteristic zero, each ordering of seven distinct roots $U_i=4a_i$ of $F(U;c,t,R)$ over $k$ lifts over $\bar k$ to a symmetric matrix $H$ with diagonal $a_i$,~\eqref{eq:minor-cond}, and $H^2+H=6I_7$ (descending to $k$ whenever all required edge square roots lie in $k$); when all seven $a_i$ are distinct and nonzero, this lift is unique up to diagonal sign switching. In the notation $(E,J,K,\rho,m,C_*,T_*,R_*)$ of Section~\ref{subsec:triple-lift}, the signed principal-triple Schur quartic $N(X)$ satisfies the rational identity (polynomial after clearing denominators)
\[
  4^7(X^3-EX^2+JX-K)N(X) = m\,F(4X;\,C_*/m,\,T_*/m,\,R_*/m),
\]
and identifies the unordered-triple quotient $T/(S_4\times S_3)$ birationally with $\AAsp^3_{E,K,\rho}$.
\item[(b)] On every real interior witness in $\Zopen(\RR)$ with all $1+a_ia_j>0$, one has the sharp bounds
\[
  R<6144 \qquad\text{and}\qquad t>\frac{512}{27}+\frac{128(c+170/3)^2}{6144-R},
\]
with $R\to 6144^-$ attained uniquely (up to permutation and switching) at the singular boundary point $P_0$ of diagonal $((3/4)^4,(-4/3)^3)$. (By contrast, merely real split fibers of $F$ exist for $R>6144$ with negative edges.)
\item[(c)] Let $K$ be a field of characteristic zero over which $F(U;c,t,R)$ splits into seven distinct roots $U_1,\dots,U_7\in K$ with all edges $1+a_ia_j\ne 0$. Define $b_i\in K^\times/(K^\times)^2$ by $A_R(U_i)$ when $A_R(U_i)\ne 0$ and $2B_t(U_i)$ otherwise. Then $[1+a_ia_j]=[b_ib_j]$ for all $i<j$ and $\prod_{i=1}^7 [b_i]=[2]$. The nonzero-edge hypothesis is necessary: at $(c,t,R)=(-28,224/5,512)$, $F$ is simple with nonzero roots including $\pm 4$ (so $1+a_ia_j=0$).
\item[(d)] Existence of a rational interior witness $P\in\Zopen(\QQ)$ (with $H=H(P)$) of parameters $(c,t,R)\in\QQ^3$ is equivalent to $R\ne 0$ together with seven distinct nonzero rational abscissas $U_1,\dots,U_7$ satisfying $U_iU_j+16\ne 0$ ($i<j$) and rational points $(U_i,y_i,z_i)$ on the affine fiber product (generically of genus~$3$, with unique twist class $[\lambda]=[2]$ in $\lambda y^2=A_R(U)$, $2\lambda z^2=B_t(U)$, $\lambda yz=8Q_c(U)$)
\[
  \mathcal{X}_{R,t,2}:\quad 2y^2=A_R(U),\qquad 4z^2=B_t(U),
\]
cut out by the single quartic section $yz=4Q_c(U)$.
\item[(e)] \emph{(Sign-independent elliptic $2$-descent congruence.)} Whenever $t(27t-512)\ne 0$ and $(U_i,y_i,z_i)\in\mathcal{X}_{R,t,2}(\QQ)$ are seven rational lifts above distinct roots of $F$, the points $E_i=(U_i,z_i)$ on the elliptic curve $E_{t}:4z^2=B_t(U)$ (with origin at $\infty$) satisfy
\[
  \sum_{i=1}^7 E_i \;\equiv\; (0,16) \pmod{2E_{t}(\QQ)},
\]
independent of the signs of the $z_i$ and including rational $2$-torsion points.
\end{enumerate}
\end{theorem}

\begin{theorem}[Boundary geometry, local solubility, and extending Brauer classes]\label{thm:local}
\leavevmode
\begin{enumerate}
\item[(a)] At $(c,t,R)=(-22,80,0)$, $Z$ has a unique (up to switching and permutation of equal entries) rational point $\Qpt$ with $H_Q=H(\Qpt)$ of diagonal $(-3/4,\allowbreak -3/4,\allowbreak 5/4,\allowbreak 0,\allowbreak -3/4,\allowbreak 0,\allowbreak 0)$. The point $\Qpt$ is smooth on $Z$, with the three zero diagonal entries as local parameters; three smooth rational conics in $Z$, each isomorphic on its projector open to $7x^2=3(y^2+yz+z^2)$, pass through $\Qpt$ along the three coordinate axes. Let $S_0\subset\Gr(2,5)$ be the closure of the dominant $a_7=0$ boundary component with column-$7$ signs fixed to $+1$; the dominant component of its slice $a_1=a_2=3/4$ over the $c$-line is birational to a genus-$3$ curve covering an elliptic curve over $\QQ$ of degree~$2$.
\item[(b)] At $(c,t,R)=(-170/3,512/27,6144)$, the singular rational boundary point $P_0$ has Zariski tangent space of dimension~$7$ and exact affine tangent cone cut out by $9$ quadrics in $7$ variables with Hilbert function $3n^2+3n+1$. Its projectivization in $\PP^6$ is a smooth del~Pezzo surface of degree~$6$, rational over $\QQ$.
\item[(c)] Local interior witnesses in $\Zopen(\QQ_v)$ exist for every place $v$ of $\QQ$ (both $\RR$, on either side of $R=0$ as well as for $R\to 6144^-$, and every $\QQ_p$). Consequently, no finite set of classes in the unramified Brauer group of a smooth projective model of $Z$ (containing the smooth open around $\Qpt$) or of $T$ obstructs $\Zopen(\QQ)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Monodromy and coordinate-pencil finiteness]\label{thm:pencils}
\leavevmode
\begin{enumerate}
\item[(a)] Over $\QQ(c,t)$ and $\QQ(c,t,R)$, the Galois groups of $F_6$, $F$, and the function-field extension $Z\to\AAsp^3_{c,t,R}$ are $S_6$, $S_7$, and $W(D_7)=2^6\rtimes S_7$, respectively, matching the geometric monodromy groups over $\overline{\QQ(c)}(t)$ and $\overline{\QQ(c,R)}(t)$. On the generic $t$-line, their Galois closures have genera $301$, $3361$, and $215041$.
\item[(b)] \emph{(Coordinate-pencil finiteness.)} Fix any two rational numbers for two of the coordinates $(c,t,R)$. Then on the remaining coordinate line there are only finitely many rational values at which $F(U;c,t,R)$ splits into seven distinct nonzero rational roots (even without imposing edge-squareness or positivity).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:pencils}(b) complements \cite{rStation123}, which proves finiteness of Diophantine rational fibers of any fixed rational septic map; here finiteness holds unconditionally for all specializations with seven distinct nonzero rational roots along every coordinate pencil of $F$, including pencils with constant roots. Our main birational theorem establishes that the exceptional Grassmannian threefold and its natural small-group quotients are all of general type. This is independent of the general-type results of \cite{rStation151,rStation240,rStation244} for ambient $X_m$, selected graph varieties $X_G$, and regular-quadruple or Gibbs sextuple moduli: a subvariety of a general-type variety can have any Kodaira dimension (indeed, the quotient $T/(S_4\times S_3)$ is rational and the Piezas--Dujella--Kazalicki threefold $Y_3$ in \cite{rStation244} has $\kappa(Y_3)=1$), and $Z$ is cut out by non-regular spectral equations rather than a hyperplane arrangement.

\begin{theorem}[General type of $T_0$, $T/\Gamma$, and $Z$]\label{thm:kodaira}
Let $T_0$ be the ordered six-root cover of $\AAsp^2_{c,t}$ for $F_6$, and let $T$ be the ordered seven-root cover of $\AAsp^3_{c,t,R}$ for $F$. Then:
\begin{enumerate}
\item[(a)] $\kappa(T_0)=2$ (general type).
\item[(b)] For every subgroup $\Gamma\in\{1,C_7,D_7,F_{21}\}$ of $S_7$ (where $D_7$ has order~$14$ and $F_{21}=C_7\rtimes C_3$ acts affinely on seven letters), the quotient threefold $T/\Gamma$ has maximal Kodaira dimension $\kappa(T/\Gamma)=3$ (general type).
\item[(c)] The signed witness threefold $Z$ has $\kappa(Z)=3$. In particular, none of $T_0$, $T/\Gamma$ ($\Gamma\in\{1,C_7,D_7,F_{21}\}$), or $Z$ is unirational or covered by a dominant family of rational or elliptic curves.
\end{enumerate}
\end{theorem}

Finally, we investigate spectral deformations away from $Z$, the rank-$5$ witness-frame stratum, and an orthogonal Euclidean distance-matrix obstruction inspired by rational-distance heptagons \cite{KreiselKurz2008}.

\begin{theorem}[Spectral rigidity, rank-$5$ geometry, and distance-matrix rank]\label{thm:deform}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{(Local and generic rigidity of $(3,3,1)$ perturbations.)} Along a nonempty open subset of the smooth locus of $Z$ containing $\Qpt$, there is no local algebraic or real-analytic departure from $Z$ to a family of diagonalizable witness frames with eigenspace dimensions $(3,3,1)$.
\item[(b)] \emph{(Rank-$5$ extension chart and transverse positive real branch.)} Extending an invertible principal $5$-block $G$ with distinct nonzero diagonal entries to a rank-$5$ witness frame of order~$7$ is governed by two finite zeros of a degree-$16$ section on a genus-$5$ curve, together with one cross-edge equation and the distinctness and nonvanishing filters; a generic invertible signed $5$-block admits no rank-$5$ completion of order~$7$. Over $\RR$, however, the signature-$(3,2)$ rank-$5$ stratum contains a smooth four-dimensional real germ of inertia $(3,2,2)$ at an algebraic boundary frame $K_7$ whose diagonal lies in $K=\QQ(\sqrt{13})$ and whose entries lie in $K(\sqrt{p_*/2},\sqrt{1+a},\sqrt{7})$ ($p_*=4+\sqrt{13}$, $a=(p_*-p_*^{-1})/2$); its distinct-positive locus is nonempty and accumulates at $K_7$.
\item[(c)] \emph{(Euclidean squared-distance rank obstruction.)} For every $n\ge 3$, every $a_1,\dots,a_n\in\RR$ (with $a_j=\tan\phi_j$), and all $c_1,\dots,c_n\in\RR^\times$, the off-diagonal matrix $M^{(c)}$ with entries $M^{(c)}_{jk}=(1-\delta_{jk})c_j^2c_k^2(1+a_ja_k)$ satisfies $\rank M^{(c)}\ge n-1$ and
\[
  \det M^{(c)} = \frac{(-1)^n}{4}\prod_{j=1}^n c_j^4(1+a_j^2)\left((n-2)^2-\left|\sum_{j=1}^n e^{2\iu\phi_j}\right|^2\right).
\]
Consequently, literal Euclidean or spherical chord realizations $d_{jk}=|c_jc_k|\sqrt{1+a_ja_k}$ are impossible on $S^1$ for $n\ge 5$, in $\RR^2$ or on $S^2$ for $n\ge 6$, and in $\RR^3$ or on $S^3$ for $n\ge 7$.
\end{enumerate}
\end{theorem}

\paragraph{Scope and non-claims.}
None of our theorems proves the existence or nonexistence of a rational point in $\Zopen(\QQ)$ or of a rational Diophantine septuple. Theorem~\ref{thm:local}(c) does not decide the full Brauer--Manin set of the open variety $\Zopen$ (nor classes ramified on the boundary), nor does it extend \cite{rStation171} to all primes on the rank-$5$ stratum (interior points of $Z$ have rank~$7$). Theorem~\ref{thm:kodaira} places no prohibition on isolated low-genus curves or sporadic rational points, Theorem~\ref{thm:deform}(a) does not classify disjoint three-eigenvalue components or non-semisimple complex Jordan blocks, and we do not determine the Kodaira dimension of the genus-$4$ pairing-fibration quotient $T/(V_4\times S_3)$ in Section~\ref{sec:monodromy}.

\paragraph{Exact symbolic verification.}
The companion script \texttt{verify\_paper.py} (documented in Section~\ref{sec:verify}) recomputes the finite algebraic certificates, factorizations, residue-field cluster decompositions, Puiseux contact faces, affine valuation slack bounds, cycle-type Riemann--Hurwitz counts, Gr\"obner basis, and matrix identities cited in Sections~\ref{sec:spectral}--\ref{sec:deform} using exact SymPy expressions, with one recorded execution log \texttt{verify\_paper.log}. All geometric, arithmetic, and all-valuations deductions are proved in the text.

\section{Witness frames, two-eigenvalue spectra, and \texorpdfstring{$Z_{3,7}$}{Z(3,7)}}\label{sec:spectral}

\subsection{Witness frames, regularity, and inertia}\label{subsec:witness-basics}

Given distinct nonzero $a_1,\dots,a_n\in K^\times$ ($K\subset\CC$), $\{a_1,\dots,a_n\}$ is a $K$-rational Diophantine $n$-tuple if and only if there exists a symmetric matrix $H\in\Sym_n(K)$ with diagonal $H_{ii}=a_i$, all off-diagonal entries $H_{ij}\ne 0$, and every principal $2\times 2$ minor equal to $-1$:
\begin{equation}\label{eq:minor-cond}
  \det H[\{i,j\}] = a_ia_j - H_{ij}^2 = -1 \qquad (1\le i<j\le n).
\end{equation}
Omitting $H_{ij}\ne 0$ would allow pairs with $a_ia_j=-1$. Equivalently, the Hadamard (entrywise) square satisfies
\begin{equation}\label{eq:hadamard}
  H\circ H = \one\one^T + aa^T - I_n,
\end{equation}
where $a=(a_1,\dots,a_n)^T$ and $\one=(1,\dots,1)^T$. Diagonal sign conjugation $H\mapsto D_\epsilon H D_\epsilon$ ($D_\epsilon=\diag(\epsilon_1,\dots,\epsilon_n)$, $\epsilon_i=\pm 1$) preserves~\eqref{eq:minor-cond} and is called \emph{switching}.

Regularity of triples and quadruples is encoded by principal determinants of $H$, \emph{for compatible sign choices}. For a $3\times 3$ witness frame $H_3$ on $(a,b,c)$ with off-diagonal entries $x,y,z$, reducing modulo $x^2=1+ab$, $y^2=1+ac$, $z^2=1+bc$ yields
\[
  \det H_3 = -(a+b+c+2abc) + 2xyz,
\]
whose product over the two sign choices of $xyz$ is $R_3(a,b,c)=(a+b-c)^2-4(1+ab)$. A regular triple ($R_3=0$) therefore admits a sign choice with $\det H_3=0$. Similarly, extending $(a,b,c)$ by the regular fourth entry $d=a+b+c+2abc+2xyz$ with the compatible column $(az+xy,\,by+xz,\,cx+yz)^T$ yields $\det H_4=+1$ identically \cite{rStation155,rStation239}. Other switching classes of the same regular data do not share these determinants (cf.\ the relative triangle-sign partition of \cite[Theorem~1]{rStation239}): on the regular quadruple $\{1,3,8,120\}$, taking positive off-diagonal entries $(2,3,11,5,19,31)$ gives $\det H_4=1$, whereas negating $H_{12}$ and $H_{34}$ yields $\det H_3=-120$ and $\det H_4=-51831$.

\begin{remark}[Real inertia bound \cite{rStation121}]\label{rem:inertia}
If $H\in\Sym_n(\RR)$ satisfies~\eqref{eq:hadamard} and has nonzero inertia $(p,q)$, writing $H=U\diag(I_p,-I_q)U^T$ identifies $H\circ H$ as the Gram matrix of the row tensor squares $u_i^{\otimes 2}\in\Sym^2(\RR^{p+q})$ under the induced form of signature $(\binom{p+1}{2}+\binom{q+1}{2},\,pq)$. On the common kernel of $\one^T$ and $a^T$ (of dimension at least $n-2$, with equality for nonconstant $a$), equation~\eqref{eq:hadamard} restricts to $-I$, so $pq\ge n-2$. This recovers the inertia bound $n\le pq+2$ of \cite[Theorem~1]{rStation121} (forcing $\rank H\ge 4$ for $n=5$, nonzero inertia $(2,2)$ at $(n,\rank)=(6,4)$, and $\rank H\ge 5$ for $n=7$). An independent sharp algebraic realization of signature $(3,2)$ at $n=7$ is constructed in Section~\ref{subsec:rank5}.

As a brief free-diagonal aside for distinct real $a_i$, a real symmetric matrix $M$ with $M_{ij}^2=1+a_ia_j$ ($i\ne j$) cannot have $\rank M\le 2$ for $n\ge 6$: on two disjoint triples, any two row vectors and any two column vectors in a rank-$2$ factorization are linearly independent because the $2\times 2$ minors of the off-diagonal squared block have determinants $\pm(a_i-a_j)(a_k-a_l)\ne 0$, yet three distinct points of $\PP^1$ have linearly independent Veronese squares, forcing rank~$3$ on the squared $3\times 3$ block. Similarly, if $M\circ M=\one\one^T+aa^T$ (diagonal $M_{ii}^2=1+a_i^2$) and $\rank M=3$, then $n\le 4$: the span $W$ of the $n$ row tensor squares in $\Sym^2(\RR^3)$ (dimension~$6$) has restricted form of rank~$2$, so $\dim W-2\le 6-\dim W$, giving $\dim W\le 4$; five distinct points of $\PP^2$ impose $5$ independent conic conditions unless four are collinear (for each point, pairing the other four into two lines missing it separates them), while four collinear points span $\Sym^2(\RR^2)$ on which the induced quadratic form has rank $0$, $1$, or $3$, never~$2$.
\end{remark}

\subsection{Rational two-eigenvalue spectra}\label{subsec:two-eig}

\begin{proof}[Proof of Theorem~\ref{thm:spectral}(a)]
For any witness frame $H\in\Sym_n$ with trace $S_1=\sum_{j=1}^n a_j$, equation~\eqref{eq:minor-cond} gives
\[
  (H^2)_{ii} = a_i^2 + \sum_{j\ne i}(1+a_ia_j) = (n-1) + S_1 a_i \qquad (1\le i\le n).
\]
If $(H-\mu_1 I_n)(H-\mu_2 I_n)=0$ with eigenvalue multiplicities $(p,q)$ ($p+q=n$), then $S_1=p\mu_1+q\mu_2$ and $(H^2)_{ii}=(\mu_1+\mu_2)a_i-\mu_1\mu_2$. Comparing these two affine functions of $a_i$ at two distinct diagonal values forces
\[
  (p-1)\mu_1+(q-1)\mu_2 = 0, \qquad \mu_1\mu_2 = -(n-1).
\]
Neither multiplicity can equal $1$ (since $n-1>0$). Replacing $H$ by $-H$ and ordering $p\ge q\ge 2$ with $\mu_1>0$ gives
\[
  \mu_1^2 = (n-1)\frac{q-1}{p-1}, \qquad \mu_2 = -\frac{n-1}{\mu_1}.
\]
Thus $\mu_1,\mu_2\in\QQ$ if and only if $(n-1)(q-1)(p-1)$ is a rational square. (Note that if a rational matrix $H$ has a conjugate quadratic pair of irrational eigenvalues $\pm\sqrt{n-1}$, then $n$ is even, $p=q=n/2$, and $\tr H=0$; our theorem classifies rational eigenvalue pairs.) Table~\ref{tab:two-eig} lists all values of $\mu_1^2$ for $4\le n\le 10$. The unique rational square for $4\le n\le 9$ is $\mu_1^2=4$ at $(n,p,q)=(7,4,3)$, yielding $\mu_1=2$, $\mu_2=-3$, $S_1=4\cdot 2+3(-3)=-1$, and $P=(2I_7-H)/5$ with $P^2=P=P^T$, $\tr(P)=3$. At $n=10$ (and more generally $n=1+s^2$ for every odd $s\ge 3$), $(p,q)=(n/2,n/2)$ gives $\mu=\pm s$.
\end{proof}

\begin{table}[t]
\centering
\caption{All values of $\mu_1^2=(n-1)(q-1)/(p-1)$ for $2\le q\le \lfloor n/2\rfloor$ and $4\le n\le 10$.}
\label{tab:two-eig}
\begin{tabular}{@{}rl@{}}
\toprule
$n$ & $\mu_1^2$ (increasing $q$) \\
\midrule
$4$ & $3$ \\
$5$ & $2$ \\
$6$ & $5/3,\; 5$ \\
$7$ & $3/2,\; \mathbf{4}$ \\
$8$ & $7/5,\; 7/2,\; 7$ \\
$9$ & $4/3,\; 16/5,\; 6$ \\
$10$ & $9/7,\; 3,\; 27/5,\; \mathbf{9}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Johnson-scheme Pl\"ucker equations and the real threshold dichotomy}\label{subsec:plucker-sign}

For $H=H(P)=2I_7-5P$ with $P^2=P=P^T$, $\tr(P)=3$, substituting $a_i=2-5P_{ii}$ and $H_{ij}=-5P_{ij}$ into~\eqref{eq:minor-cond} gives the $21$ quadratic equations
\begin{equation}\label{eq:proj-eq}
  5(P_{ii}P_{jj}-P_{ij}^2) - 2(P_{ii}+P_{jj}) + 1 = 0 \qquad (1\le i<j\le 7).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:spectral}(b)]
On the nondegenerate open chart of $\Gr(3,7)$ where the standard quadratic form restricts nondegenerately to a $3$-plane with basis matrix $V\in K^{7\times 3}$, we have $P=V(V^TV)^{-1}V^T$. Let $p_C=\det V_C$ be the Pl\"ucker coordinates ($C\in\binom{[7]}{3}$) and set $x_C=p_C^2/\det(V^TV)$, so $\sum_C x_C=1$ by Cauchy--Binet. Applying Cauchy--Binet to $\det(V^T\diag(s_1,\dots,s_7)V)$ and differentiating at $s_1=\dots=s_7=1$ gives $P_{ii}=\sum_{C\ni i} x_C$ and $\det P[\{i,j\}]=\sum_{C\supset\{i,j\}} x_C$. Writing $S_k(i,j)=\sum_{|C\cap\{i,j\}|=k} x_C$ ($k=0,1,2$) and using $S_0+S_1+S_2=1$, $P_{ii}+P_{jj}=2S_2+S_1$, equation~\eqref{eq:proj-eq} becomes
\[
  5S_2 - 2(2S_2+S_1) + (S_0+S_1+S_2) = 2S_2 - S_1 + S_0 = 3S_2 + 2S_0 - 1 = 0.
\]
Let $A\in\ZZ^{21\times 35}$ be the affine coefficient matrix of $3S_2+2S_0=1$ (with entries $3,0,2$ for $|C\cap\{i,j\}|=2,1,0$) and let $B_*\in\{0,1\}^{7\times 21}$ be the vertex-edge incidence matrix (of rank~$7$). For any vertex $i$ and any $3$-subset $C$, the sum of $A_{e,C}$ over the $6$ edges $e\ni i$ equals $2\cdot 3=6$ if $i\in C$ and $3\cdot 2=6$ if $i\notin C$, so $B_*A=6\one_{7\times 35}$.

Subtracting $\sum_C x_C=1$ from each equation yields the centered homogeneous coefficient matrix $J_*=A-\one_{21\times 35}$ with entries $2,-1,1$ for $|C\cap\{i,j\}|=2,1,0$. Direct exact matrix computation verifies $B_*J_*=0$, $\rank(J_*)=14$, and $J_*J_*^TJ_*=75J_*$, so $J_*J_*^T/75$ is the orthogonal projector onto $\operatorname{im}(J_*)\subset\RR^{21}$ (and $J_*^TJ_*/75$ is the orthogonal projector onto $\operatorname{im}(J_*^T)\subset\RR^{35}$). Because $B_*J_*=0$ while $B_*\one_{21}=6\one_7\ne 0$, the constant vector $\one_{21}$ does not lie in $\operatorname{im}(J_*)$, giving $\rank(A)=\rank(J_*)+1=15$. Over $\CC$, the $21$-dimensional edge permutation module has commutant dimension~$3$ (the three pair-intersection orbits) and contains the $7$-dimensional vertex module (trivial plus standard), so its orthogonal complement $\operatorname{im}(J_*)$ is the $14$-dimensional irreducible $S_7$-module $V_2=(5,2)$; the $35$-dimensional triple module has commutant dimension~$4$ and contains these three irreducibles via incidence and $J_*^T$, leaving one distinct $14$-dimensional irreducible $(4,3)$ in $\ker(J_*)$. Geometric irreducibility and dimension~$3$ of $\Zopen$ are proved in Proposition~\ref{prop:lift-irred}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spectral}(c)]
Set $D_i=3-4a_i$ ($1\le i\le 7$) and $\mathsf{U}=[\one,\,a]\in\RR^{7\times 2}$. Since $P=(2I_7-H)/5$ and $H\circ H=\one\one^T+aa^T-I_7$, expanding $(2-a_i)^2=a_i^2+1+(3-4a_i)$ gives
\begin{equation}\label{eq:Pop}
  25(P\circ P) = \diag(D_1,\dots,D_7) + \mathsf{U}\mathsf{U}^T.
\end{equation}
Because $P$ is a real symmetric rank-$3$ positive semidefinite matrix, $P\circ P$ is positive semidefinite of rank at most $\binom{3+1}{2}=6$. Notice also that $\sum_{i=1}^7 D_i = 21 - 4\sum_{i=1}^7 a_i = 25$.

\emph{Case 1: no $D_i$ vanishes.} Then $\diag(D)$ is invertible, and the block matrix
\[
  \mathcal{B} = \begin{pmatrix} \diag(D) & \mathsf{U} \\ \mathsf{U}^T & -I_2 \end{pmatrix}
\]
has two Schur complements: eliminating $-I_2$ yields $25(P\circ P)\succeq 0$, while eliminating $\diag(D)$ yields $-T'$, where $T'=I_2+\mathsf{U}^T\diag(D)^{-1}\mathsf{U}$. Comparing negative inertia gives
\[
  2 = n_-(\mathcal{B}) = n_-(\diag D) + n_+(T').
\]
Evaluating $T'$ on $v=(-3/4,1)^T$ yields $(\mathsf{U} v)_i=a_i-3/4=-D_i/4$, hence
\[
  v^T T' v = \frac{25}{16} + \sum_{i=1}^7 \frac{(-D_i/4)^2}{D_i} = \frac{25}{16} + \frac{1}{16}\sum_{i=1}^7 D_i = \frac{25}{8} > 0.
\]
Thus $n_+(T')\ge 1$, so $n_-(\diag D)\le 1$. On the other hand $n_-(\diag D)=0$ would make $25(P\circ P)$ strictly positive definite of rank~$7$, contradicting $\rank(P\circ P)\le 6$. Hence $n_-(\diag D)=1$: exactly one entry has $a_i>3/4$.

\emph{Case 2: some $D_i=0$ (say $a_7=3/4$).} The $(7,7)$ entry of $25(P\circ P)$ is $1+9/16=25/16>0$, and the $(j,7)$ entry is $1+3a_j/4=(25-3D_j)/16$. Eliminating the seventh row and column of $25(P\circ P)$ produces the $6\times 6$ positive semidefinite Schur complement
\[
  S_6 = \diag(D_1,\dots,D_6) + \frac{1}{25} D' (D')^T, \qquad D'=(D_1,\dots,D_6)^T,
\]
as verified directly from $(1+a_ia_j)-\frac{16}{25}(1+\frac{3}{4}a_i)(1+\frac{3}{4}a_j)=D_iD_j/25$. On the nonzero entries of $D'$, the same block-inertia argument with scalar Schur complement $1+\frac{1}{25}\sum_{j\le 6} D_j = 1 + \frac{25}{25} = 2 > 0$ preserves inertia, so no $D_j$ can be negative (hence no $a_j>3/4$). If only $D_7$ vanished, $S_6$ would be positive definite and $\rank(P\circ P)=7$, impossible; thus at least two entries equal $3/4$. Finally, every index $i$ with $a_i=3/4$ has $P_{ii}=1/4$, and for any two such indices $P_{ij}^2=(1+9/16)/25=1/16=P_{ii}P_{jj}$. Since $P$ is a real orthogonal projection, the columns $P e_i$ ($a_i=3/4$) have squared norm $1/4$ and pairwise inner products $\pm 1/4$, hence are all parallel to a single unit vector $u\in\operatorname{im}(P)$. Consequently $\sum_{a_i=3/4} (P_{ii})=\sum_{a_i=3/4} \langle u,e_i\rangle^2 \le \|u\|^2 = 1$, forcing at most $4$ entries to equal $3/4$.
\end{proof}

\subsection{Exact generic non-regularity}\label{subsec:nonreg}

For four or five entries $a_1,\dots,a_m$ with elementary symmetric polynomials $e_k$ (taking $e_5=0$ when $m=4$), define the symmetric regularity polynomial
\begin{equation}\label{eq:reg-poly}
  \mathcal{R}(a_1,\dots,a_m) = (e_1 - e_5)^2 - 4(1 + e_2 + e_4).
\end{equation}
For $m=4$, $\mathcal{R}(a,b,c,d)=(a+b-c-d)^2-4(ab+1)(cd+1)$ is the standard regular-quadruple polynomial $R_4$. For $m=5$, writing $s_1,\dots,s_4$ for the elementary symmetric functions of $a_1,\dots,a_4$ and $X=a_5$, we have the exact identity
\[
  \big((s_4-1)^2 X - s_1(s_4+1) - 2s_3\big)^2 - 4\prod_{1\le i<j\le 4}(1+a_ia_j) = (s_4-1)^2\,\mathcal{R}(a_1,a_2,a_3,a_4,X),
\]
so $\mathcal{R}=0$ is precisely the symmetric reduced regular-quintuple polynomial $R_5$ (vanishing, for example, on $\{1,3,8,120,777480/8288641\}$).

\begin{proof}[Proof of Theorem~\ref{thm:spectral}(d)]
In Section~\ref{subsec:qpt} we exhibit an explicit rational witness matrix $H_Q\in Z(\QQ)$ with diagonal $(-3/4,-3/4,5/4,0,-3/4,0,0)$ lying in the geometrically irreducible dominant closure $Z$ (Proposition~\ref{prop:lift-irred} and Proposition~\ref{prop:qpt}). Evaluating~\eqref{eq:reg-poly} and the principal $4$-minor on the first four and first five entries of $H_Q$ gives exact rational nonvanishing certificates
\[
  R_4 = \frac{21}{16} \ne 0, \qquad R_5 = \frac{231}{64} \ne 0, \qquad \det H_Q[\{1,2,3,4\}] = 8 \notin \{0,1\},
\]
while $s_4=0\ne 1$. Because $Z$ is $S_7$-invariant and irreducible, permutation translates of $H_Q$ show that each of the $35$ conditions $R_4=0$, $21$ conditions $R_5=0$, and $35$ conditions $\det H_4\in\{0,1\}$ cuts out a proper closed subset of $Z$. Their finite union is therefore proper.
\end{proof}

\section{The master identity and reconstruction}\label{sec:master}

\subsection{Base algebra and sharp real bounds}\label{subsec:real-bounds}

With $A_R,B_t,Q_c,F$ as in~\eqref{eq:master-polys}, expanding $F(U;c,t,R)$ explicitly yields
\begin{multline}\label{eq:F-expanded}
  F(U;c,t,R) = U^7 + 4U^6 + (c+4)U^5 + (2c-t+16)U^4 + \Big(\frac{Rt}{512}+\frac{c^2}{4}-6t+224\Big)U^3\\
  + (8c-9t+896)U^2 + (96c+2112-R)U + 2R.
\end{multline}
Setting $e_0=1$, $e_1=-1$, $e_5=\frac{9}{16}e_3+\frac{5}{32}e_2-\frac{99}{128}$, $e_7=\frac{1}{2}e_6-\frac{3}{16}e_2-\frac{27}{128}$, and
\[
  e_4 = \frac{207}{256}-\frac{23}{64}e_2-\frac{21}{32}e_3-\frac{1}{4}e_6+\frac{5}{8}e_2^2+\frac{3}{4}e_2e_3-e_2e_6-2e_3e_6,
\]
the substitution $c=16e_2-4$, $t=64e_3+32e_2+8$, $R=1536e_2-4096e_6+1728$ matches $4^7\sum_{i=0}^7 (-1)^i e_i (U/4)^{7-i}$ coefficient by coefficient with~\eqref{eq:F-expanded}. Put $c_0=-170/3$, $t_0=512/27$, and $d=F(3)$. Direct calculation gives
\begin{equation}\label{eq:d-ident}
  F'(3) = F(3) = d, \qquad 512\,d = 27\big((R-6144)(t-t_0) + 128(c-c_0)^2\big).
\end{equation}
Furthermore $\disc_U(F)=-2^{-44}d\Delta^2$ (Section~\ref{subsec:monodromy}), where $\Delta\in\ZZ[c,t,R]$ has $t$-degree~$4$.

\begin{proof}[Proof of Theorem~\ref{thm:master}(b)]
On any real split simple fiber of $F$, $\disc_U(F)>0$ forces $\Delta\ne 0$ and $d<0$; in particular $3$ cannot be a root (by $F'(3)=F(3)$, a root at~$3$ is always multiple). For a real interior witness $P\in\Zopen(\RR)$ ($H=H(P)$) with all $1+a_ia_j>0$, we have $\sum_{i=1}^7 a_i=-1$ and $\prod_{i=1}^7 a_i=-R/8192$. If the number $n$ of negative entries is even, then $\prod a_i>0$ so $R<0$ ($n=0$ is impossible since $\sum a_i=-1$). Suppose $n\in\{1,3,5,7\}$ and put $m=7-n$. If $n=7$, AM--GM gives $|\prod a_i|\le 7^{-7}<3/4$. For $n\in\{1,3,5\}$, let $x>0$ and $y>0$ be the arithmetic means of the positive entries and of the magnitudes of the negative entries, respectively. Then $ny=mx+1$, and averaging the $mn$ strict inequalities $a_i(-a_j)<1$ gives $xy<1$. By AM--GM,
\[
  \prod_{i=1}^7 |a_i| \le x^m y^n = x^m\Big(\frac{mx+1}{n}\Big)^n,
\]
which is strictly increasing in $x>0$. At the boundary $mx^2+x=n$ (where $xy=1$), this upper bound equals $x^{m-n}$: for $n=1,3,5$, the positive roots are $x=1/3$, $x=3/4$, and $x=(\sqrt{41}-1)/4$, yielding bounds $1/243$, $3/4$, and $((\sqrt{41}-1)/4)^{-3}<(4/5)^3<3/4$, respectively. Hence $R=-8192\prod a_i < 8192\cdot(3/4)=6144$ strictly. With weak inequalities $1+a_ia_j\ge 0$, equality holds solely for $n=3$, $x=3/4$, $y=4/3$, with all four positive entries equal to $3/4$ and all three negative entries equal to $-4/3$; the two diagonal blocks of $P=(2I_7-H)/5$ then have traces $1$ and $2$ and zero cross block, uniquely fixing $P_0=\diag(\frac{1}{4}J_4, I_3-\frac{1}{3}J_3)$ up to permutation and switching. Substituting $R<6144$ and $d<0$ into~\eqref{eq:d-ident} gives $t>t_0+128(c-c_0)^2/(6144-R)$, excluding the singular cubic $B_{t_0}$ (since $\disc_U(B_t)=-2^{20}t(27t-512)$) on the entire real witness interior. Sharpness of both bounds as $R\to 6144^-$ and the existence of merely real split fibers with $R>6144$ (and negative edges) are established in Proposition~\ref{prop:local-arcs}.
\end{proof}

\subsection{Signed principal-triple reconstruction and lift existence}\label{subsec:triple-lift}

Let $a,b,\ell$ be three labelled diagonal entries of a witness frame $H=H(P)$ with $H^2+H=6I_7$, off-diagonal entries $x,y,z$, and set $E=a+b+\ell$, $J=ab+a\ell+b\ell$, $K=ab\ell$, and $\rho=xyz$. Then $\rho^2=1+J+EK+K^2$. For the principal $3\times 3$ block $C=2I_3-H_{123}$ of $M=2I_7-H$, direct reduction modulo the three edge equations gives
\[
  D = \det C = 2-3E+2K-2\rho, \qquad (\adj C)_{ii} = m_i = 3-2E+2i \quad (i\in\{a,b,\ell\}).
\]
Because $M=5P$ has rank~$3$, any fourth vertex with diagonal $X$ and connecting column $w=(w_a,w_b,w_\ell)^T$ of $H$ satisfies $w_i^2=1+iX$ and the vanishing principal $4$-minor equation $w^T(\adj C)w = D(2-X)$. For each $i\in\{a,b,\ell\}$ with complementary pair $\{j,k\}=\{a,b,\ell\}\setminus\{i\}$, put $s_i=2(\adj C)_{jk}w_jw_k$. Moving the diagonal terms to the left yields $L + s_a + s_b + s_\ell = 0$, where
\begin{align*}
  L &= 9-4E-2D + (3E-4J+D)X,\\
  T_i &= 4\big(m_jm_k - D(2-i)\big)(1+jX)(1+kX) = s_i^2,\\
  W_* &= 4\big(D^2 + 2m_am_bm_\ell - D(18-11E+4J)\big)(1+EX+JX^2+KX^3) = s_a s_b s_\ell,
\end{align*}
using the adjugate $2$-minor identity $(\adj C)_{jk}^2=m_jm_k-D(2-i)$ and the adjugate determinant identity. Multiplying the four sign conjugates $L+\epsilon s_a+\eta s_b+\epsilon\eta s_\ell$ ($\epsilon,\eta\in\{\pm 1\}$) defines the quartic norm polynomial
\begin{equation}\label{eq:schur-quartic}
  N(X) = L^4 - 2L^2\sum_i T_i + 8LW_* + 2\sum_i T_i^2 - \Big(\sum_i T_i\Big)^2.
\end{equation}
Writing $(X^3-EX^2+JX-K)N(X)=\sum_{i=0}^7 n_i X^{7-i}$ with $m=n_0$, and setting
\[
  C_* = 16n_2-4m, \qquad T_* = -64n_3+2C_*+16m, \qquad R_* = 8192n_7,
\]
substituting $J=\rho^2-1-EK-K^2$ verifies the exact rational identity for $m\ne 0$ (which holds as a polynomial identity in $E,K,\rho,X$ after clearing denominators)
\begin{equation}\label{eq:schur-master}
  4^7(X^3-EX^2+JX-K)N(X) = m\,F(4X;\,C_*/m,\,T_*/m,\,R_*/m).
\end{equation}
In particular, $n_1=m$, forcing trace $-1$.

\begin{proposition}[Necessity, lift existence, specialization uniqueness, and irreducibility]\label{prop:lift-irred}
\leavevmode
\begin{enumerate}
\item[(a)] For every point of $\Zopen$, every principal $3\times 3$ block $C$ of $M=2I_7-H$ is invertible, $N(X)$ has exact degree~$4$ with roots the four complementary entries, and~\eqref{eq:schur-master} holds. Consequently, $\Zopen$ maps into the parameter space of $F(U;c,t,R)$, and the quotient $T/(S_4\times S_3)$ is birational to $\AAsp^3_{E,K,\rho}$.
\item[(b)] For any field $k$ of characteristic zero, each ordering of seven distinct roots of $F(U;c,t,R)$ over $k$ lifts over $\bar k$ to a symmetric matrix $H$ with diagonal $a_i=U_i/4$,~\eqref{eq:minor-cond}, and $H^2+H=6I_7$ (with $H_{ij}\ne 0$ whenever $1+a_ia_j\ne 0$, and descending to $k$ whenever all required edge square roots lie in $k$). When all seven roots are distinct and nonzero, this lift is unique up to diagonal sign switching.
\item[(c)] The signed interior $\Zopen$ is geometrically irreducible of dimension~$3$, and every $3$-dimensional component of the full projector locus~\eqref{eq:proj-eq} meets $\Zopen$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(a)} Let $P\in\Zopen$ ($H=H(P)$) and choose any three indices $a,b,\ell$. The $3\times 3$ block $C$ cannot have rank $\le 1$ because its $2\times 2$ minors $3-2(i+j)$ cannot all vanish for distinct $a,b,\ell$. If $\rank(C)=2$, then $\adj C=\alpha uu^T$ for some nonzero vector $u$, so the $4$-minor equation becomes $(u_1w_1+u_2w_2+u_3w_3)^2=0$ and its sign-norm is a constant times the square of $\prod_{\epsilon,\eta}(u_1w_1+\epsilon u_2w_2+\eta u_3w_3)$, a polynomial in $w_i^2=1+iX$ of degree at most~$2$ that is nonzero because the three linear polynomials $1+iX$ have independent square classes over $\Qbar(X)$. A nonzero square of degree at most~$4$ cannot vanish at four distinct entries, contradiction. Hence every principal $3\times 3$ block $C$ is invertible. For invertible $C$, $N(X)$ cannot vanish identically because vanishing of one factor $L+s_a+s_b+s_\ell$ would force all off-diagonal entries of $\adj C$ to vanish (by independence of the square classes of $1+iX$), making $C$ diagonal and hence forcing all three edges to vanish, impossible. Having four distinct roots forces $\deg N=4$, so~\eqref{eq:schur-master} gives necessity on all of $\Zopen$.

Over independent variables $a,b,\ell$, $1+J+EK+K^2=(1+ab)(1+a\ell)(1+b\ell)$ is nonsquare, defining an irreducible double cover of $\AAsp^3_{a,b,\ell}$. The map to $(c,t,R)$ is defined generically with finite fibers (entries are roots of $F$, and $\rho$ has at most two signs) and is therefore dominant by dimension; the explicit specialization in Example~\ref{ex:triple-lift} shows $m\ne 0$, separability of $F$, and that the two signs of $\rho$ produce two distinct irreducible quartics. Since $T$ is irreducible (its $S_7$-monodromy in Proposition~\ref{prop:monodromy} is proved directly from $F$, independently of the pairing fibration), the ordered-three-root cover is irreducible and birational to this double cover of $\AAsp^3_{a,b,\ell}$. Quotienting by $S_3\times S_4$ yields the rational field $\QQ(E,K,\rho)$ since $J=\rho^2-1-EK-K^2$.

\emph{(b)} Work first at the geometric generic point of $T$. For any four-set $\{1,2,3,4\}$, the two quartics $N^\pm$ from $\{1,2,3\}$ are coprime generically (by specialization to the two distinct irreducible quartics of Example~\ref{ex:triple-lift}) and $N$ has simple roots. Since all edges are generically nonzero, each sign factor of $N$ is a local branch of $X$, so a simple root determines a unique sign class for the $4$-block up to switching. Applying this to all four omitted vertices of the $4$-block shows that its four triangle products agree with those prescribed by the triple construction. Fixing signs on a star at vertex~$1$ and recovering every remaining edge from the triangle product yields a consistent symmetric matrix $M=2I_7-H$ whose principal $4$-minors all vanish.

To show $\rank M=3$, write $m_I=\det M_I$; all $2$- and $3$-minors are generically nonzero. By $S_7$-symmetry on the irreducible cover $T$, either all principal $5$-minors vanish or none does. Suppose all principal $5$-minors $m_{ijklm}\ne 0$. Pivoting on $\{i,j\}$, the $5\times 5$ Schur complement has diagonal $m_{ijk}/m_{ij}$ and vanishing principal $2$-minors. Rescaling its diagonal to $1$ over $\Qbar$, every off-diagonal entry is $\pm 1$, and a $3\times 3$ sign matrix with unit diagonal has determinant $2(\epsilon_{12}\epsilon_{13}\epsilon_{23}-1)\in\{0,-4\}$. Nonvanishing forces every triangle determinant to be $-4$, so $m_{ijklm}=-4m_{ijk}m_{ijl}m_{ijm}/m_{ij}^2$. Comparing pivots $\{i,j\}$ and $\{i,k\}$ on any two remaining vertices $l,m$ cancels $m_{ijk}$ and yields $r_lr_m=1$, where $r_l=m_{ijl}m_{ik}/(m_{ikl}m_{ij})$. Since there are four choices of a remaining vertex (hence six pairs $\{l,m\}$), every $r_l^2=1$, so $m_{ijl}^2/m_{ij}^2=C_{il}$ is independent of $j$. Interchanging $j,l$ gives $C_{il}/m_{il}^2=d_i\ne 0$ independent of $l$, and interchanging $i,j$ forces $d_i(3-2a_i-2a_l)^2=d_j(3-2a_j-2a_l)^2$ for all five $a_l$. As a polynomial identity in $a_l$, this forces $d_i=d_j$ and $a_i=a_j$, contradiction. Hence every principal $5$-minor vanishes; every sign triangle in the Schur complement is balanced ($+1$), so it has rank~$1$ and $\rank M=3$.

Next, $\tr M=15$ and $\sum_{i<j}m_{ij}=63-12\sum a_i=75$, whence $\tr(M^2)=(\tr M)^2-2\sum m_{ij}=75$. The explicit $\Qpt$ splitting chart of Proposition~\ref{prop:local-arcs} (using only $F$ and the implicit function theorem) yields a nonempty Euclidean open box of simple real parameters with all $1+a_ia_j>0$, which is Zariski dense. Over its intersection with the generic good open, the glued matrix $M$ is real symmetric of rank~$3$ with nonzero eigenvalues $\lambda_1,\lambda_2,\lambda_3\in\RR$ satisfying $\sum\lambda_i=15$ and $\sum\lambda_i^2=75$. Equality in Cauchy--Schwarz forces $\lambda_1=\lambda_2=\lambda_3=5$, so $M^2=5M$ holds on a Zariski-dense subset and therefore generically on $T$.

Adjoining the $21$ off-diagonal entries by monic equations $H_{ij}^2=1+a_ia_j$ to the finite ordered-root cover $\Tbar$ and imposing the closed matrix equation $H^2+H=6I_7$ gives a finite morphism whose image is closed and contains the generic point of $T$; hence every ordering of seven distinct roots of $F$ over a field $k$ of characteristic zero lifts over $\bar k$ (and the dominant component maps onto $\Tbar$). Whenever all $H_{ij}$ lie in $k$, the matrix $H$ descends to $k$.

For uniqueness at a simple point with distinct nonzero entries: on the smooth ordered-three-root cover over the simple locus of $\AAsp^3_{c,t,R}$, the generic triangle product $\rho$ is integral over the coordinate ring, hence regular by normality, and coincides with the triple formula on the open where $m\ne 0$ by density. Thus every lift produces the same prescribed triangle products on every triple. If all edges are nonzero, fixing a star recovers the unique switching class immediately. Even if some edges vanish, distinct nonzero entries can have at most one vanishing edge incident to each vertex (a matching), so we can pick a triple with all three internal edges nonzero and fix it up to switching. Each remaining column has at most one zero entry; if it has none, simplicity of $N(X)$ fixes its sign class uniquely; if it has one zero (say $1+a_1X_0=0$), passing to a local square-root parameter $u^2=1+a_1X$ shows that each vanishing sign class contributes two conjugate factors vanishing at $u=0$, so two distinct classes would force vanishing order $\ge 4$ in $u$, contradicting simplicity of $N(X)$ (order~$2$ in $u$). The remaining entries are then uniquely determined by the vanishing Schur complement of the invertible triple.

\emph{(c)} Over the open subset where all $a_i$ are distinct and nonzero and all $1+a_ia_j\ne 0$, adjoining the $21$ square roots is finite \'etale; its connected components are disjoint, normal, and dominate $T$. By Proposition~\ref{prop:monodromy}, the generic orbit of the lift is a single geometric component of degree~$64$ over $T$, and uniqueness in~(b) excludes any other component over $\Zopen$, proving that $\Zopen$ is geometrically irreducible of dimension~$3$. On the full projector locus~\eqref{eq:proj-eq}, any stratum with fewer than three distinct nonzero diagonals has dimension $\le 2$ (by finiteness over diagonals); otherwise choosing three distinct nonzero diagonals makes the remaining four entries algebraic over them via the nonzero-norm step of~(a) (which holds even for repeated complementary entries, since a nonzero polynomial $N(X)$ still annihilates them), giving dimension $\le 3$. In a $3$-dimensional component, the three chosen entries are algebraically independent, $N(X)$ has Galois group $S_4$ over the labelled triple field with $\rho$, and the trace constraint $\sum_{i=1}^7 a_i=-1$ applied under transpositions in $S_4$ forces all four roots of $N(X)$ to appear with multiplicity~$1$, so the component meets $\Zopen$.
\end{proof}

\subsection{Unique twist class \texorpdfstring{$[\lambda]=[2]$}{[lambda]=[2]}, conic model, and arithmetic equivalence}\label{subsec:twist-equiv}

Put $L(x,y,c,R)=512\,\Res_t(F(x),F(y))/(x-y)$ and $D_{xy}=xy(x+y+2)-8(x+y+3)$. Direct symbolic computation verifies $\deg_c(L)=2$, leading coefficient $[c^2]L=-128x^2y^2(xy-9)$, and the two fundamental identities
\begin{equation}\label{eq:sqclass-idents}
  L_c^2 - 4([c^2]L)\cdot L = (xyD_{xy})^2(xy+16)A_R(x)A_R(y), \qquad
  \Res_U(F,A_R) = 2\,f_3(c,R)^2,
\end{equation}
where $f_3\in\ZZ[c,R]$ is the primitive degree-$2$-in-$c$ factor of $\disc_t(d\Delta)$ appearing in Section~\ref{sec:kodaira}.

\begin{proof}[Proof of Theorem~\ref{thm:master}(c)--(d)]
Assume $F(U;c,t,R)$ splits into seven distinct roots $U_1,\dots,U_7\in K$ over a field $K$ of characteristic zero (necessarily infinite). At any root $U_0$ of $F$, equation~\eqref{eq:master-polys} gives $A_R(U_0)B_t(U_0)=128Q_c(U_0)^2$. If $U_0=0$ then $A_R(0)=4608$ and $B_t(0)=1024$ are both nonzero; if $U_0\ne 0$ and $A_R(U_0)=B_t(U_0)=0$, then $Q_c(U_0)=0$, so $128Q_c^2-A_RB_t$ vanishes to order $\ge 2$ at $U_0$, contradicting simplicity of $F$. Thus $b_i\in K^\times/(K^\times)^2$ is well defined on every split simple fiber, and $A_R(U_i)\equiv 2B_t(U_i)\pmod{(K^\times)^2}$ whenever both are nonzero.

Assume further that all edges $1+a_ia_j\ne 0$. Pick a formal line $(c,t,R)+h(c_1,t_1,R_1)$ in a generic direction in $K^3$ avoiding the finitely many polynomial hypersurfaces cut out by the norms (down to $K[c,t,R]$) of the auxiliary factors $x,y,D_{xy},A_R(U_i),B_t(U_i),f_3$ (none of which vanishes identically, by generic independence of two roots and the norm identity). By Hensel's lemma, the seven specified simple roots $U_i\in K$ lift uniquely to $K[[h]]$, where $L=0$ and~\eqref{eq:sqclass-idents} yield $(1+a_ia_j)A_R(U_i)A_R(U_j)\in(K((h))^\times)^2$ and $\prod_{i=1}^7 A_R(U_i)=2f_3^2\in 2(K((h))^\times)^2$. Replacing $A_R(U_i)$ by $2B_t(U_i)$ whenever $A_R(U_i)$ vanishes at $h=0$ yields units in $K[[h]]^\times$ whose products with $1+a_ia_j$ (also a unit by hypothesis) are squares in $K((h))^\times$. A square unit in $K((h))$ has a unit square root in $K[[h]]$ and hence square residue in $K^\times$. Specializing $h=0$ proves $[1+a_ia_j]=[b_ib_j]$ and $\prod_{i=1}^7[b_i]=[2]$ universally, including at $R=0$ or zeros of $A_R$ or $B_t$. (In standard $(c,t,R)$ order, the script explicitly certifies $A_R(-2)=0$ on the simple fiber $(-40,80,-256)$, $B_t(-2)=0$ on $(-40,256,512)$, the irreducible simple fiber $(0,1,512)$ illustrating the split-roots hypothesis, and the zero-edge simple fiber $(-28,224/5,512)$ with roots $\pm 4$ showing necessity of the nonzero-edge hypothesis.)

If all $21$ edges are nonzero squares in $K$, then all seven classes $[b_i]$ coincide; since $7$ is odd, $\prod_{i=1}^7[b_i]=[2]$ forces $[b_i]=[2]$ for every $i$. Conversely, $[b_i]=[2]$ for all $i$ forces every nonzero edge $1+a_ia_j$ to be a nonzero square in $K$. (At $R=0$, $A_0(U)=2(16(U+3))^2$ and $F_6(-3)=9(c+22)^2/4$, so $-3$ is never a root of a simple sextic and every nonzero edge is automatically a nonzero square on $T_0$.)

For part~(d), let $P\in\Zopen(\QQ)$ with $H=H(P)$. By Proposition~\ref{prop:lift-irred}(a) and part~(c), its parameters $(c,t,R)\in\QQ^3$ satisfy $R\ne 0$, the seven abscissas $U_i=4a_i$ are distinct and nonzero with $U_iU_j+16\ne 0$, and $[b_i]=[2]$ yields rational $(y_i,z_i)$ with $2y_i^2=A_R(U_i)$, $4z_i^2=B_t(U_i)$, and $y_iz_i=4Q_c(U_i)$ (choosing signs via $z_i=4Q_c(U_i)/y_i$ when $y_i\ne 0$, and directly via $Q_c(U_i)=0$ when $y_i=0$). Conversely, given rational $(c,t,R)$ with $R\ne 0$ and seven distinct nonzero rational abscissas $U_i$ ($U_iU_j+16\ne 0$) admitting rational points on $\mathcal{X}_{R,t,2}$ with $yz=4Q_c(U)$, multiplying $2y_i^2=A_R(U_i)$ and $4z_i^2=B_t(U_i)$ gives $A_R(U_i)B_t(U_i)=8y_i^2z_i^2=128Q_c(U_i)^2$, so $F(U_i;c,t,R)=0$. Since $\deg F=7$, these are all seven roots of $F$; every $b_i$ has class $[2]$, so every $1+a_ia_j$ is a nonzero rational square, and Proposition~\ref{prop:lift-irred}(b) supplies a rational witness lift $P\in\Zopen(\QQ)$ (whose matrix $H=H(P)$ has entries in $\QQ$ since all edge square roots are rational). Notice that counting distinct nonzero abscissas rather than raw points on $\mathcal{X}_{R,t,2}$ is essential to exclude simultaneous sign mates $(U_i,-y_i,-z_i)$.
\end{proof}

\begin{remark}[Rational conic parametrization]\label{rem:conic-param}
For $R\notin\{0,6144\}$, the smooth conic $2y^2=A_R(U)$ is parametrized by $y=48+sU$, giving $U=N(s)/D_s(s)$ with $N=192s-3072+R$ and $D_s=2(256-s^2)$ (handling $U=0$ directly and $D_s=0$ projectively). Homogenizing $F,A_R,B_t,Q_c$ at $(N,D_s)$ gives $A_h=2(48D_s+sN)^2$ and $512NF_h=128Q_h^2-2(48D_s+sN)^2D_s^3B_h$. When in addition $t(27t-512)\ne 0$ and $\Res_U(A_R,B_t)\ne 0$, the resulting hyperelliptic octic $(2D_s^2z)^2=D_sB_h$ is smooth of genus~$3$; when $A_R$ and $B_t$ share a root, the octic acquires a double factor (for example at $(c,t,R)=(0,256,-256)$, where $F$ is simple with no zero edges yet $A_RB_t/128=512(U+2)^2(2U+9)(U^2-2U+2)$ and $(s-24)^2$ divides $D_sB_h$, giving normalization genus~$2$). The degree-$14$ polynomial $G(s)=F_h$ is generically irreducible (checked at $(c,t,R)=(0,1,512)$ and confirmed by the transitive $14$-letter monodromy in Section~\ref{subsec:monodromy}), so there is no generic septic factorization.
\end{remark}

\subsection{Abel divisors, elliptic \texorpdfstring{$2$}{2}-descent congruence, and explicit lifts}\label{subsec:explicit-lifts}

On the smooth generic chart ($R\notin\{0,6144\}$, $t(27t-512)\ne 0$, $\Res_U(A_R,B_t)\ne 0$), the fiber product $X=\mathcal{X}_{R,t,2}$ is a degree-$4$ cover of $\PP^1_U$ branched with index~$2$ at six distinct points (two roots of $A_R$, three finite roots of $B_t$, and $\infty$), with two ramified points over each, giving $2g(X)-2=-8+12=4$, i.e., $g(X)=3$. The simultaneous sign involution $(y,z)\mapsto(-y,-z)$ has genus-$2$ quotient $Y:w^2=A_RB_t/128$ ($w=yz/4$). On $Y$ (with $R\ne 0$ and simple section roots $U_i$), setting $O_+=(0,192)$, the norm $(Q_c-w)(Q_c+w)=4UF$ yields the principal divisor
\[
  \operatorname{div}_Y(w-Q_c) = O_+ + \sum_{i=1}^7 (U_i,Q_c(U_i)) - 8\infty \qquad (R\ne 0),
\]
using $\ord_\infty U=-2$, $\ord_\infty w=-5$, and a local square-root parameter at any simple branch point where $Q_c=0$.

On the real witness range $t>512/27$, $B_t$ has a unique real root, and a shared nonreal conjugate pair of $A_R,B_t$ would have product~$9$, forcing the real root $r$ of $B_t$ to satisfy $9-r^2=-512/t$ and $9r=-1024/t$, hence $(r+6)(2r-3)=0$, impossible since $r=-6$ gives $t=512/27$ and $r=3/2$ makes $t<0$. Thus at most one real root can be shared (as at $(c,t,R)=(0,256,-256)$ above), in which case normalizing removes the shared square factor and gives $g(X)=2$, $g(Y)=1$, while retaining the original function $w$ on the normalization preserves the divisor identity above. Pulling back to $X$ (counting branch pullbacks with ramification multiplicity) replaces each point by $P_i+\iota P_i$, which sums to zero on the elliptic quotient $E_{t}:4z^2=B_t(U)$; flipping one sign changes the elliptic sum by $2E_i$, so the sign conditions alone impose no fixed equality in $E_t(\QQ)$ in general. On the boundary $R=0$ with $t(27t-512)\ne 0$, setting $Z_e=2z$ on $Z_e^2=B_t$ with $Z_e=Q_c/(2(U+3))$ gives $Q_c-2(U+3)Z_e$ of pole order~$8$ and double zero at $P_*=(0,32)$ (for $c\ne -22$), so the six roots satisfy $\sum_{i=1}^6 P_i = -2P_*$ on $E_t$, cutting out a pencil inside the $5$-dimensional projective space $|8\infty-2P_*|$.

\begin{proof}[Proof of Theorem~\ref{thm:master}(e)]
Assume $t(27t-512)\ne 0$, so $E_t:4z^2=B_t(U)$ is smooth. Put $k=t/4$, $X_E=kU$, $Y_E=kz$, giving the monic Weierstrass model $Y_E^2=f(X_E)=k^2B_t(X_E/k)/4$ with $f'(k\theta)=kB_t'(\theta)/4$ at each root $\theta$ of $B_t$. In the cubic \'etale algebra $\mathcal{A}=\QQ[T]/(B_t(T))$, define the standard $2$-descent map $\delta:E_t(\QQ)\to \mathcal{A}^\times/(\mathcal{A}^\times)^2$ sending $\infty\mapsto 1$ and $(X_0,Y_0)\mapsto X_0-k\theta$, replacing any vanishing component $X_0=k\theta$ by $f'(k\theta)$. For any nonvertical line $Y_E=\ell(X_E)$ meeting $E_t$ in $P_1,P_2,P_3$, evaluating $f-\ell^2$ at a branch abscissa $e=k\theta$ gives $\prod_{j=1}^3(X_j-e)=\ell(e)^2$ when $\ell(e)\ne 0$, while if $\ell(e)=0$ (say $X_1=e$), the other two factors satisfy $(X_2-e)(X_3-e)=f'(e)$, so inserting the derivative replacement yields $f'(e)^2$; vertical lines yield inverse pairs. Thus $\delta$ is a homomorphism. To verify $\ker\delta=2E_t(\QQ)$, let $(X_0,Y_0)\in\ker\delta$, choose Galois-equivariant roots $r_1,r_2,r_3$ with $r_j^2=X_0-e_j$ (zero if $X_0=e_j$) and overall sign fixing $r_1r_2r_3=-Y_0$, and let $s_1,s_2,s_3$ be the elementary symmetric functions of $r_1,r_2,r_3$; the polynomial identity
\[
  \prod_{j=1}^3 (w+r_j^2) - (s_3-s_1w)^2 = w(w-s_2)^2
\]
shows that the rational line $Y_E=s_3-s_1(X_E-X_0)$ passes through $(X_0,-Y_0)$ and is tangent to $E_t$ at the rational abscissa $X_0+s_2$, exhibiting $(X_0,Y_0)\in 2E_t(\QQ)$ (including $s_2=0$ by intersection multiplicity).

Now let $E_i=(U_i,z_i)$ ($1\le i\le 7$) be seven rational lifts above the distinct roots of $F$, and put $E_*=(0,16)$. At any root $\theta$ of $B_t$ not among the $U_i$, evaluating the quotient of $\prod_{i=1}^7\delta(E_i)$ by $\delta(E_*)$ gives
\[
  \frac{-k^7F(\theta)}{-k\theta} = \frac{k^6\cdot 128Q_c(\theta)^2}{512\theta^2} = \left(\frac{k^3Q_c(\theta)}{2\theta}\right)^2.
\]
If instead $U_i=\theta$ for some $i$, then $\theta\ne 0$ (as $B_t(0)=1024$), $Q_c(\theta)=0$, $A_R(\theta)=2y_i^2\ne 0$, and differentiating~\eqref{eq:master-polys} gives $512\theta F'(\theta)=-A_R(\theta)B_t'(\theta)$. The six remaining factors contribute $k^6F'(\theta)$, so inserting the derivative component $f'(k\theta)=kB_t'(\theta)/4$ yields
\[
  \frac{k^6F'(\theta)\,f'(k\theta)}{-k\theta}
  = \frac{k^6(-2y_i^2B_t'(\theta)/(512\theta))(kB_t'(\theta)/4)}{-k\theta}
  = \left(\frac{k^3 y_i B_t'(\theta)}{32\theta}\right)^2,
\]
whence $\delta(\sum_{i=1}^7 E_i)=\delta(E_*)$ and $\sum_{i=1}^7 E_i\equiv E_*\pmod{2E_t(\QQ)}$.
\end{proof}

\begin{example}[Explicit principal-triple lifts]\label{ex:triple-lift}
Taking the secant $s=3-2r$ on $5r^2+3s^2=8$ through $(1,1)$ yields $r=19/17$, $s=13/17$ and the rational Diophantine triple $(-3/4,5/4,-96/289)$ with edge roots $(1/4,19/17,13/17)$. On $T_0$, imposing the last two entries produces two rational pairs
\[
  (c,t) = \Big(-\frac{110789542}{673081},\,\frac{67586601396992}{453038032561}\Big),\quad
  \Big(-\frac{17257166}{810645},\,\frac{53653980069584}{657145316025}\Big),
\]
both with smooth $B_t$ and an irreducible residual quartic. On the threefold, the two signs of $\rho$ in~\eqref{eq:schur-quartic} give the two primitive residual quartics (descending powers of $X$):
\begin{align*}
  &740648316816 X^4 + 864943968600 X^3 + 202485245889 X^2 \\
  &\qquad - 40472021024 X - 8596715520,\\[2pt]
  &26400845269264 X^4 + 30831436949400 X^3 + 6353247731481 X^2 \\
  &\qquad - 1429798317696 X - 120982740480.
\end{align*}
Both quartics and their cubic pairing resolvents are irreducible over $\QQ$ with nonsquare discriminants, so both have Galois group $S_4$. This certifies generic coprimality of $N^\pm$ used in Proposition~\ref{prop:lift-irred}.
\end{example}

\section{Boundary geometry, local solubility, and Brauer classes}\label{sec:local}

\subsection{The smooth rational point \texorpdfstring{$\Qpt$}{Qpt} and the normalized \texorpdfstring{$S_0$}{S0} slice}\label{subsec:qpt}

\begin{proposition}[Smoothness, coordinate conics, and $S_0$ slice]\label{prop:qpt}
Theorem~\ref{thm:local}(a) holds.
\end{proposition}

\begin{proof}
Consider the rational conic $C:7x^2=3(y^2+yz+z^2)$ (nonsingular since its Hessian determinant is nonzero). Setting $e=(1,1,0,0,0)^T$, $f=(0,0,1,1,1)^T$, and $w=(x,-x,y,z,-y-z)^T$ (so $w^Tw=20x^2/3$ on $C$), form the $5\times 5$ block $H_5=2I_5-2ee^T-\frac{2}{3}ff^T-5ww^T/(w^Tw)$ and border it by the columns $e-f$ and $e+f$ with bottom-right block $\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ to obtain $H_C\in\Sym_7$. Exact reduction modulo $7x^2-3(y^2+yz+z^2)$ verifies $\tr H_C=-1$, $H_C^2+H_C=6I_7$, and~\eqref{eq:minor-cond} for all $21$ pairs on the projector open $x\ne 0$. Because the $3$-plane $\operatorname{im}(2I_7-H_C)$ is spanned by two constant vectors and the padded vector $(w^T,0,0)^T$, wedging with the fixed $2$-plane shows that the projective closure of $C$ in Pl\"ucker space is a linearly embedded plane conic. Evaluating at $(x,y,z)=(3,1,4)$ produces an explicit rational witness matrix $H_Q=H(\Qpt)$ with diagonal $(-3/4,-3/4,5/4,0,-3/4,0,0)$ and $(c,t,R)=(-22,80,0)$.

Every witness lift of this diagonal is switch- and permutation-equivalent to $H_Q$. Indeed, on the zero triangle $\{4,6,7\}$, a positive triangle product switches to all $+1$ off-diagonals, giving $3I_3-J_3$ in $M=2I_7-H$; its null vector $\one_3$ would have to pair to zero with every connecting column by real positive semidefiniteness of $M$, impossible for three $\pm 1$ entries. Thus the zero triangle has negative product and switches to all $-1$ off-diagonals, giving block $I_3+J_3$ with inverse $I_3-\frac{1}{4}J_3$. Rank~$3$ of $M$ fixes each remaining diagonal via $a=-1+(\sum w_i)^2/4$, leaving up to column negation one column type for $5/4$ and three distinct types for $-3/4$ (repeating a $-3/4$ column would force an off-diagonal entry of magnitude $11/4$ instead of $5/4$).

Since the $S_7$- and switching-invariant dominant closure $Z$ maps finitely onto $\Tbar$ (Proposition~\ref{prop:lift-irred}), it specializes to $H_Q$, giving local dimension $\ge 3$ at $H_Q$. Because all off-diagonal entries of $H_Q$ are nonzero, the seven diagonal entries $v=(v_1,\dots,v_7)$ give \'etale local coordinates on the full signed witness space near $H_Q$, with matrix velocity $Y_{ii}=v_i$ and $Y_{ij}=(a_iv_j+a_jv_i)/(2H_{Q,ij})$. The linear map $v\mapsto H_QY+YH_Q+Y$ has rank~$4$, and its restriction to the four nonzero-diagonal columns $\{1,2,3,5\}$ still has rank~$4$. Hence the tangent dimension of the full projector locus~\eqref{eq:proj-eq} at $H_Q$ is $7-4=3$, equal to the dimension of the dominant closure $Z$ there; thus the local germ of the projector locus at $H_Q$ is smooth, irreducible, and coincides with $Z$ (in particular, the conic $C$ lies in $Z$), with the three zero diagonal entries $(a_4,a_6,a_7)$ as smooth local parameters. Along the tangent direction $(dx,dy,dz)=(0,-3,2)$ of $C$ at $(3,1,4)$, $a_4$ varies nontrivially while $a_6=a_7=0$ remain constant; permuting the zero triangle and restoring the matrix by switching and permuting equal entries yields three rational conics in $Z$ through $\Qpt$ whose tangent lines are the three coordinate axes in these smooth local parameters.

Let $S_0\subset\Gr(2,5)$ be the closure of the dominant ordered $a_7=0$ boundary component with the signs in column~$7$ fixed to $+1$. On $a_7=0$ with column-$7$ signs $+1$, we have $H_6\one_6=-\one_6$ and $H_6^2+H_6+J_6=6I_6$, so $H_6=2I_6-\frac{1}{2}J_6-5P_2$ with $P_2\in\Gr(2,\one_6^\perp)\cong\Gr(2,5)$; its diagonal function field is $k(T_0)$ (at a generic simple sextic, choosing three nonzero letters places $0$ among the four distinct complementary entries, so the norm argument and star switching still determine $H_6$ uniquely). Because $S_0$ maps finitely onto $\Tbar_0$, it specializes onto the slice $U_1=U_2=3$ ($a_1=a_2=3/4$), which fixes $t$ via $d_6=F_6(3)=0$. On the dominant reduced component of this slice over the $c$-line, $P_4^*(U)=F_6/(U-3)^2$ satisfies
\[
  81\,P_4^*\!\left(\frac{16(z^2-1)}{3}\right) = g(z)g(-z), \qquad
  g(z) = 256z^4+128z^3-240z^2-(122+3c)z+122+3c.
\]
Here $c(z)$ has degree~$4$ with pole partition $(3,1)$ and $\disc_z(g)=-5308416(c-626)(3c+58)^2(3c+122)$, where $c=-58/3$ has two double roots. The monodromy group over $\Qbar(c)$ is transitive with a $3$-cycle at $\infty$ and transpositions at $c=626,-122/3$, hence primitive and equal to $S_4$. Since $g(z)$ and $g(-z)$ are generically coprime, the splitting curve of $g$ equals the ordering curve for the four remaining diagonals and has genus $2g-2=24(-2+\frac{3}{2}+\frac{2}{3})=4$, i.e., $g=3$.

A transposition in $S_4$ fixes two points above each of the two transposition fibers ($4$ fixed points total), so the degree-$2$ quotient of the splitting curve by a transposition has genus~$1$. At $c=-122/3$, substituting $c=-122/3+80s^2$ and $z=sX$ into $g(z)$ yields $s^2(240(1-X^2)+128sX^3-240sX+256s^2X^4)$, whose divided specialization $240(1-X^2)$ has two simple rational roots $X=\pm 1$, while the other two roots $3/4$ and $-5/4$ of $g(z)|_{c=-122/3}=16z^2(4z-3)(4z+5)$ are also simple rational numbers; hence all four roots lift in $\QQ[[s]]$ with residue field $\QQ$, supplying a $\QQ$-rational point on both curves so the quotient is an elliptic curve over $\QQ$. Finally, on the normalized signed surface, the four $g$-roots sum to $-1/2$, while the remaining four entries of rows $1$ and $2$ must sum to $-1-3/4-H_{12}\in\{-1/2,-3\}$; $S_4$-transpositions forbid any proper nonempty subset of the four $g$-roots from having constant sum, forcing $H_{12}=-5/4$ and both rows $1$ and $2$ to use the four $g$-roots $(z_0,z_1,z_2,z_3)$. The six remaining off-diagonal entries of the complementary $4\times 4$ block $B$ then satisfy the six linear equations given by the four row-sum relations $B\one_4=-\one_4-2(z_0,z_1,z_2,z_3)^T$ (from $H_6\one_6=-\one_6$) and the first two rows of the product relation for $B(z_0,z_1,z_2,z_3)^T$ (from $H_6^2+H_6+J_6=6I_6$), whose $6\times 6$ coefficient matrix has generically nonzero determinant $2(z_2-z_3)(z_0+z_1-z_2-z_3)$.
\end{proof}

\subsection{The projectivized tangent cone at \texorpdfstring{$P_0$}{P0}}\label{subsec:p0-cone}

\begin{proof}[Proof of Theorem~\ref{thm:local}(b)]
At $H_0=H(P_0)$, where $P_0=\diag(\tfrac{1}{4}J_4,\,I_3-\tfrac{1}{3}J_3)$ and the diagonal is $((3/4)^4,(-4/3)^3)$, the linearized equations in the $28$ symmetric coordinates of $H^2+H=6I_7$, $\tr H=-1$, and~\eqref{eq:minor-cond} have exact rank~$21$: the cross-edge equations force the four diagonal variations in the first block to be equal and the three in the second block to be $16/9$ times that value, trace forces them to zero, all within-block variations vanish, and the $4\times 3$ cross block $X$ satisfies $\frac{1}{4}J_4X=\frac{1}{3}XJ_3$. Let $\chi\in\{\pm 1\}^{4\times 3}$ have rows $(1,1,1),(1,-1,-1),(-1,1,-1),(-1,-1,1)$, and over $\QQ(\omega)$ ($\omega^2+\omega+1=0$) set $e=(1,\omega,\omega^2)^T$, $\bar e=(1,\omega^2,\omega)^T$. Then the $7$-dimensional Zariski tangent space is parametrized by
\[
  X = S\,\one_4\one_3^T + \chi(ue^T + v\bar e^T), \qquad S\in\CC,\; u=(u_1,u_2,u_3)^T,\; v=(v_1,v_2,v_3)^T.
\]
Working modulo the cube of the local maximal ideal $\mathfrak{m}^3$, all within-block perturbations have order $\ge 2$. Let $\alpha=(\alpha_1,\dots,\alpha_4)^T$ be the second-order diagonal variation of the first block, with mean $\bar\alpha=\frac{1}{4}\sum\alpha_i$. The cross-edge equations $a_ia_j-H_{ij}^2=-1$ show that $X\circ X$ is the sum of a row vector and a column vector modulo $\mathfrak{m}^3$; contracting $X\circ X$ on the left by $\chi_i^T$ and on the right by $\bar e$ and $e$ annihilates row and column terms and yields $24(Su_i+v_jv_k)=0$ and $24(Sv_i+u_ju_k)=0$ for every cyclic permutation $(i,j,k)$ of $(1,2,3)$. Meanwhile, the within-block edge equations in the $4\times 4$ block determine its second-order matrix variation as $Y_4=\frac{8}{5}\diag(\alpha)-\frac{3}{10}(\alpha\one_4^T+\one_4\alpha^T)$, and the $4\times 4$ block of $H^2+H=6I_7$ modulo $\mathfrak{m}^3$ gives $H_{0,4}Y_4+Y_4H_{0,4}+Y_4+XX^T=0$. Contracting against $\one_4$ and $\chi_i$ yields $4\bar\alpha+12S^2=0$ and $8\bar\alpha+24u_iv_i=0$, whence $u_iv_i=S^2$ ($i=1,2,3$). Thus the associated graded ideal contains the $9$ quadrics
\begin{equation}\label{eq:delpezzo-quadrics}
  Su_i + v_jv_k = 0, \qquad Sv_i + u_ju_k = 0, \qquad u_iv_i - S^2 = 0 \qquad (\{i,j,k\}=\{1,2,3\}).
\end{equation}
With respect to the grevlex order on $(u_1,u_2,u_3,v_1,v_2,v_3,S)$, these $9$ quadrics already form a reduced Gr\"obner basis whose leading monomials are precisely the $9$ nonadjacent pairs of the $6$-cycle $(u_1,v_3,u_2,v_1,u_3,v_2)$. The standard monomials are therefore $S^a$ times monomials supported on a single vertex or an adjacent pair of the $6$-cycle, giving Hilbert function $1+6n+6\binom{n}{2}=3n^2+3n+1$ (dimension~$3$, degree~$6$). On the torus $S=1$, substituting $u=(x,y,-1/(xy))$ and $v=(1/x,1/y,-xy)$ annihilates all $9$ quadrics and sends the $6$-cycle to the six unimodular lattice rays $(1,0),(1,1),(0,1),(-1,0),(-1,-1),(0,-1)$, whose adjacent cones partition $\RR^2$ without overlap; including a homogenizing variable proves injectivity into a polynomial Laurent domain, so the $9$ quadrics generate a prime ideal $I_0$ of dimension~$3$.

Because the dominant closure $Z$ specializes to a real lift of $P_0$'s diagonal (Proposition~\ref{prop:lift-irred}(b)) and all such lifts are switch-equivalent by the two block traces, the local ring $\mathcal{O}_{Z,P_0}$ has dimension at least~$3$, hence its associated graded ring has dimension $\ge 3$. Any proper containment $I_0\subsetneq \operatorname{gr}(I_Z)$ would drop the dimension below~$3$ since $I_0$ is prime. Therefore $I_0$ is the \emph{exact} ideal of the tangent cone at $P_0$.

The projectivized cone $\mathrm{Proj}\,\CC[u,v,S]/I_0\subset\PP^6$ is covered by six smooth affine charts $\AAsp^2$: setting e.g.\ $u_1=1$ determines $S=-v_2v_3$, $v_1=S^2$, $u_2=-Sv_3$, $u_3=-Sv_2$ freely in $(v_2,v_3)$. Under $x\mapsto x/y$ and scaling by $xy$, the seven coordinate functions become the plane cubics through the three coordinate points of $\PP^2$ (up to signs), identifying the projectivized cone with the anticanonical embedding of the blowup of $\PP^2$ at three points---a smooth del~Pezzo surface of degree~$6$. Over $\QQ$ on $S=1$, complex conjugation swaps $u_i$ and $v_i$ ($u_iv_i=1$), so setting $u_j=(1+\sqrt{-3}\,t_j)/(1-\sqrt{-3}\,t_j)$ ($j=1,2$) and $u_3=-1/(u_1u_2)$ proves rationality over $\QQ$.
\end{proof}

\subsection{Uniform local arcs and absence of finite extending Brauer obstructions}\label{subsec:local-brauer}

\begin{proposition}[Split local witnesses over every completion]\label{prop:local-arcs}
Over $\RR$ and over every $\QQ_p$, $\Zopen$ admits local points arbitrarily close to $\Qpt$ (with both signs of $R$ over $\RR$) and arbitrarily close to $P_0$ (with $R<6144$ over $\RR$). Moreover, near $P_0$ there exist real parameters with $R>6144$ where $F$ has seven distinct real roots and $12$ negative edges.
\end{proposition}

\begin{proof}
\emph{Chart at $\Qpt$.} At $(-22,80,0)$ we have $F=U^3(U+3)^3(U-5)$. Put $c=-22+xh^2$, $t=80+yh$, $R=zh^3$. Dividing by $h^3$ in the clusters $U=hV$ and $U=-3-5hV/8$ produces initial equations $L(V)$ and $\frac{25}{64}L(V)$, where $L(V)=-135V^3-9yV^2+96xV+2z$, while $U=5+hV$ gives $64000V-1600y$ after dividing by $h$. Choosing $(x,y,z)=(-495/32,-90,405)$ gives $L(V)=-135(V-1)(V-2)(V-3)$ with simple roots $1,2,3$ in every characteristic-zero field. By the analytic implicit function theorem over $\QQ_v$ ($v=\infty$ or $v=p$, including $p=2,3,5$, with local convergence radii depending on $v$), sufficiently small $h\in\QQ_v^\times$ yields seven distinct nonzero roots in $\QQ_v$; the limiting edge values are among $\{1,25/16,1/16\}$, all nonzero squares, so applying the implicit function theorem to $s^2-e(h)$ lifts every edge to a nonzero square in $\QQ_v^\times$. Proposition~\ref{prop:lift-irred}(b) supplies the witness lift over $\QQ_v$, and choosing labels and diagonal switches so that the limiting matrix equals $H_Q$ yields local points of $\Zopen(\QQ_v)$ arbitrarily close to $\Qpt$ (taking $h>0$ or $h<0$ in $\RR$ achieves both signs of $R=405h^3$). (Setting $(x,y,z)=(-45/16,-45,0)$ yields slopes $0,1,2$ with $R=0$, giving smooth local interior points of $T_0$.)

\emph{Weighted chart at $P_0$.} At $(c_0,t_0,6144)$ we have $F=(U-3)^4(U+16/3)^3$. Set $R=6144+h$, $c=c_0-h/384+xh^2$, $t=t_0-h/1152+2xh^2/3+yh^3$. At $U=3+hV$ and $U=-16/3+hV$, the initial forms at orders $h^4$ and $h^3$ are $P_4(V)/13824$ and $625P_3(V)/10368$, where
\begin{align*}
  P_4(V) &= 8000000V^4 - 2500V^3 + 1728000xV^2 + 93312x^2 + 729y,\\
  P_3(V) &= 80000V^3 + 25V^2 + 20480xV - 32768y.
\end{align*}
To split $P_4$, $P_3$, and all $12$ cross edges simultaneously, seek a $4\times 3$ rational matrix $W$ with row sums $1$ whose rows have equal pairwise differences of entrywise squares. For two rows differing by a nonzero multiple of $D=(1,w,-1-w)$ ($w(1+w)(1+w+w^2)\ne 0$), normalizing the sum of the two rows to $2(D_j^{-1})_j/\sum D_j^{-1}$ and imposing parallelism for a first row $(a,b,1-a-b)$ yields $(b-wa)(1+w+w^2)=(1-w)(1+w)^2$. Prescribing $w=2,3$ solves linearly for $(a,b)=(321,291)/273$, whereupon the third root is $w=1/16$, yielding the exact $4\times 3$ matrix
\[
  W = \frac{1}{273}\begin{pmatrix} 321 & 291 & -339 \\ -287 & 253 & 307 \\ 147 & -57 & 183 \\ 183 & -123 & 213 \end{pmatrix}.
\]
Setting $k=51200/3$, $r_i=\sum_{j=1}^3 W_{ij}^2/k - 3/51200$, and $b_j=\frac{4}{3}(1/9600-\sum_{i=1}^4 W_{ij}^2/k)$ gives distinct nonzero slopes $r_1,\dots,r_4$ and $b_1,b_2,b_3$ satisfying $W_{ij}^2=k(r_i/3-3b_j/16)>0$. Matching $P_4$ to $8000000\prod(V-r_i)$ gives
\[
  x = \frac{59978161}{539295437291520}, \qquad y = -\frac{25854085357}{15829917399000494899200},
\]
which simultaneously satisfies $P_3(V)=80000\prod_{j=1}^3(V-b_j)$ identically. Within-cluster edge limits are $25/16$ and $25/9$, while cross edges expand as $-h W_{ij}^2/k + O(h^2)$. Putting $h=-k\epsilon^2$ for small $\epsilon\in\QQ_v^\times$ makes all $12$ divided cross-edge limits equal to $W_{ij}^2\in(\QQ^\times)^2$, so the implicit function theorem produces split local witnesses over every completion $\QQ_v$ (after choosing labels and switches so the limit equals $H_0$, with $R\to 6144^-$ and slack $t-t_0-128(c-c_0)^2/(6144-R)=(y+128x^2)h^3\to 0^+$ as $h\to 0^-$, certifying sharpness of both bounds in Theorem~\ref{thm:master}(b)). Conversely, taking small $h>0$ over $\RR$ yields seven simple real roots of $F$ with $R>6144$ and $12$ negative edges.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}(c)]
Local solubility over every $\QQ_v$ follows from Proposition~\ref{prop:local-arcs}. Let $V_{\mathrm{sm}}$ be the smooth locus of the geometrically integral threefold $Z$ (containing $H_Q$ by Proposition~\ref{prop:qpt}), and let $\widetilde{Z}$ be a smooth projective compactification of $V_{\mathrm{sm}}$ (obtained by characteristic-zero resolution away from $V_{\mathrm{sm}}$). Shrink $\Zopen\subset V_{\mathrm{sm}}$ if needed to a dense open $U$ on which the dominant map to a smooth projective model $\widetilde{T}$ of $T$ is a morphism. For any class $\alpha\in\Br(\widetilde{T})$, the rational map $\widetilde{Z}\dashrightarrow\widetilde{T}$ extends over the discrete valuation ring of every prime divisor on $\widetilde{Z}$ by the valuative criterion of properness, so its pullback has zero residue along every divisor and therefore extends to $\Br(\widetilde{Z})$ by purity \cite[\S 3.7 and Ch.~5]{CTS2021}.

Now fix any finite subset $\mathcal{B}\subset\Br(\widetilde{Z})$. Spread out $\widetilde{Z}$, $U$, and $\mathcal{B}$ over $\ZZ[1/N]$ for a sufficiently divisible integer $N$, enlarging $N$ so that $\widetilde{Z}$ is smooth and projective over $\ZZ[1/N]$ and $U$ has smooth geometrically integral positive-dimensional fibers over all primes $p\nmid N$. By the Lang--Weil estimates and Hensel lifting, enlarging $N$ further ensures that $U(\ZZ_p)\ne\emptyset$ for every $p\nmid N$. Let $S=\{\infty\}\cup\{p\mid N\}$. For each $v\in S$, the evaluation map $\widetilde{Z}(\QQ_v)\to\QQ/\ZZ$ of each $\alpha\in\mathcal{B}$ is locally constant; since $U$ is dense and $H_Q\in V_{\mathrm{sm}}(\QQ)$ is smooth, we may pick $P_v\in U(\QQ_v)$ sufficiently close to $H_Q$ so that $\operatorname{inv}_v(\alpha(P_v))=\operatorname{inv}_v(\alpha(H_Q))$ for all $\alpha\in\mathcal{B}$. For every $p\notin S$, pick $P_p\in U(\ZZ_p)$; by properness of $\widetilde{Z}$ over $\ZZ_p$, both $P_p$ and $H_Q$ extend to $\widetilde{Z}(\ZZ_p)$, where every $\alpha\in\mathcal{B}$ evaluates in $\Br(\ZZ_p)=0$. Hence $(P_v)_v\in U(\mathbb{A}_\QQ)$ satisfies $\sum_v \operatorname{inv}_v(\alpha(P_v))=\sum_v \operatorname{inv}_v(\alpha(H_Q))=0$ for every $\alpha\in\mathcal{B}$ by global reciprocity. Pushing $(P_v)_v$ forward to $\widetilde{T}$ yields the same conclusion for every finite subset of $\Br(\widetilde{T})$.
\end{proof}

\section{Monodromy and coordinate pencils}\label{sec:monodromy}

\subsection{Generic monodromy groups and Riemann--Hurwitz}\label{subsec:monodromy}

\begin{proposition}[Exact monodromy groups]\label{prop:monodromy}
Theorem~\ref{thm:pencils}(a) holds. Moreover, on the generic $t$-line, the intermediate quotient curves $T/\Gamma$ for $\Gamma\in\{1,C_7,D_7,F_{21},S_4\times S_3,V_4\times S_3\}$ (where $D_7$ has order~$14$, $F_{21}=C_7\rtimes C_3$ acts affinely on seven letters, and $V_4\triangleleft S_4$ is the Klein four-group) have the degrees and genera listed in Table~\ref{tab:rh-table}, and the quotient $T/(V_4\times S_3)$ fibers over $\AAsp^2_{E,u}$ ($u=\rho-K$) with generic fiber genus~$4$ (over a genus-$2$ quadratic cover).
\end{proposition}

\begin{proof}
Direct computation of discriminants yields
\begin{equation}\label{eq:disc-F}
  \disc_U(F) = -2^{-44}\,d\,\Delta^2, \qquad
  \disc_U(F_6) = -\frac{(c+22)^2}{12}\,d_6\,\Delta_6^2,
\end{equation}
where $d_6=F_6(3)$, and $\Delta\in\ZZ[c,t,R]$, $\Delta_6\in\ZZ[c,t]$ are primitive in $t$ of degrees $4$ and $3$, respectively, with leading coefficients $\mathrm{LC}_t(\Delta)=14155776R$ and $\Delta|_{R=0}=2^{26}(c+22)^2\Delta_6$.

Work over the algebraically closed constant fields $\overline{\QQ(c,R)}(t)$ for $F$ and $\overline{\QQ(c)}(t)$ for $F_6$. Solving linearly for $t$ as a rational function of $U$ gives denominators proportional to $U^2A_R(U)$ and $U(U+3)^2$, with infinity pole partitions $(3,2,1,1)$ and $(3,2,1)$, respectively. Specializing at $(c,R)=(0,512)$ and $c=0$ certifies coprimality of numerator and denominator, that the residual critical polynomial (after dividing the Wronskian by the gcd of the denominator and its derivative) has degree $9$ (resp.\ $7$), is squarefree, and is coprime to the denominator, and that the branch values of $d\Delta$ (resp.\ $d_6\Delta_6$) are simple and distinct. Thus every finite critical point is simple, so the discriminant exponents in~\eqref{eq:disc-F} force inertia to consist of one single transposition (over $d=0$ or $d_6=0$) and $4$ (resp.\ $3$) double transpositions (over the simple roots of $\Delta=0$ or $\Delta_6=0$), together with infinity inertia of cycle type $(3,2)$ (order~$6$).

Connectedness of the source line gives transitivity. In degree~$7$ (prime), transitivity implies primitivity. In degree~$6$, the square of infinity inertia is a single $3$-cycle, which cannot preserve blocks of size~$2$ (since an order-$3$ action on three blocks moves all six letters or is trivial, while internal flips have exponent~$2$); for two blocks of size~$3$, every inertia generator has a fixed point and therefore preserves both blocks, contradicting transitivity since inertia generates the geometric group over $\PP^1$. In any primitive permutation group containing a transposition, the connected components of the graph of conjugate transpositions form a block system, so the graph is connected and generates the full symmetric group. Hence the geometric monodromy groups are $S_7$ and $S_6$, forcing the arithmetic Galois groups over $\QQ(c,t,R)$ and $\QQ(c,t)$ to be $S_7$ and $S_6$ as well.

Next, over the one-root field $\overline{\QQ(c,R)}(U)$ (identifying $t$ with its rational function of $U$), the divisor of $A_R(U)/2$ has two simple zeros, so $A_R(U)/2$ is not a square there. The remaining splitting extension has group $S_6$, whose unique quadratic subfield is generated by $\sqrt{-d}$ (since a transposition in $S_6$ reverses the Vandermonde sign). At any unramified sheet above $d=0$, $-d$ has valuation~$1$ while $A_R(U)/2$ is a unit (certified at $(c,R)=(0,512)$ by $\Res_U(F|_{d=0},A_R)\ne 0$). Thus $A_R(U)/2$ stays nonsquare in the splitting field over $\overline{\QQ(c,R)}(t)$, and hence also over $\QQ(c,t,R)$. By~\eqref{eq:sqclass-idents}, the seven classes $[A_R(U_i)/2]$ satisfy $\prod_{i=1}^7[A_R(U_i)/2]=1$. Any further nontrivial relation in $\FF_2^7$ is nonconstant; adding its translate under an $S_7$-transposition swapping unlike coordinates yields a weight-$2$ vector, whose $S_7$-conjugates span the even-weight subspace; together with the all-ones vector (since $7$ is odd), this would span $\FF_2^7$, contradicting nonsquareness of $A_R(U_1)/2$. By Kummer theory, adjoining the seven square roots $y_i=\sqrt{A_R(U_i)/2}$ (choosing signs so $\prod y_i=f_3/8$) produces an extension of degree $2^6$ contained in the even signed permutation group $W(D_7)=2^6\rtimes S_7$, which has the same order $2^6\cdot 7!=322560$. Because pairwise products generate the same field over the ordered roots (modulo the single product relation), this extension coincides with the signed witness field, proving geometric integrality of $Z$ and transitivity of the $14$-letter action on conic slopes.

On the generic $t$-line, finite inertia orders are unchanged upon adjoining $y_i$ (as $A_R$-zeros lie over $t=\infty$), while at $t=\infty$ the two simple poles in $U$ over $A_R=0$ acquire index~$2$ on the conic and the triple and double poles have even $A_R$-orders, leaving $\lcm$ equal to~$6$. Riemann--Hurwitz $2g-2=|G|(-2+s/2+5/6)$ with $(|G|,s)=(720,4),(5040,5),(322560,5)$ yields genera $301$, $3361$, and $215041$. For an intermediate subgroup $\Gamma\le S_7$ of index $N=[S_7:\Gamma]$, the number of cosets fixed by $g\in S_7$ is $N|\Gamma\cap g^{S_7}|/|g^{S_7}|$; averaging over cyclic inertia groups gives the genera in Table~\ref{tab:rh-table}.

Finally, on the rational quotient $\AAsp^3_{E,K,\rho}\sim T/(S_4\times S_3)$ from Proposition~\ref{prop:lift-irred}(a), set $u=\rho-K$ and fix generic $(E,u)$. Every coefficient of the Schur quartic $N(X)=\sum_{r=0}^4 a_r X^r$ in~\eqref{eq:schur-quartic} has $K$-degree at most~$2$. Define its binary quartic invariants $I=12a_4a_0-3a_3a_1+a_2^2$ and $J_4=72a_4a_2a_0+9a_3a_2a_1-27a_4a_1^2-27a_3^2a_0-2a_2^3$, which satisfy $4I^3-J_4^2=27\disc_X(N)$ identically. Here $4I^3-J_4^2$ has exact $K$-degree~$12$ (no zero at $K=\infty$), with $\gcd(4I^3-J_4^2,I)=1$ (ruling out triple or quadruple roots of $N$) and positive $K$-degree factor degrees/multiplicities equal to $(1,1),(2,1),(3,1),(3,2)$. Thus there are $6$ simple discriminant zeros (giving transpositions on pairings) and $3$ double zeros (where local discriminant valuation is even, so without a triple root the inertia is either trivial or a double transposition, acting trivially on the $3$ pairings). Since the full group over $\QQ(E,K,\rho)$ is $S_4$ (acting as $S_3$ on pairings) and the geometric subgroup along $K$ is normal and contains a transposition, it equals $S_3$. By Riemann--Hurwitz, the quadratic cover has genus~$2$ and the full $S_3$ pairing cover ($T/(V_4\times S_3)$) has fiber genus~$4$.
\end{proof}

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{5pt}
\caption{Generic $t$-line genera and total-space birational type of quotients $T/\Gamma$.}
\label{tab:rh-table}
\begin{tabular}{@{}lrrrl@{}}
\toprule
$\Gamma\le S_7$ & $[S_7:\Gamma]$ & Class intersection sizes $(2;\,2^2;\,3\cdot 2;\,3)$ & $t$-line $g$ & Total space $T/\Gamma$ \\
\midrule
$1$ & $5040$ & $0,0,0,0$ & $3361$ & general type ($\kappa=3$) \\
$C_7$ & $720$ & $0,0,0,0$ & $481$ & general type ($\kappa=3$) \\
$D_7$ & $360$ & $0,0,0,0$ & $241$ & general type ($\kappa=3$) \\
$F_{21}$ & $240$ & $0,0,0,0$ & $161$ & general type ($\kappa=3$) \\
$S_4\times S_3$ & $35$ & $9,21,36,10$ & $11$ & rational ($\kappa=-\infty$) \\
$V_4\times S_3$ & $210$ & $3,3,0,2$ & $124$ & genus-$4$ fibration \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Finiteness on all rational coordinate pencils}\label{subsec:pencils}

\begin{proof}[Proof of Theorem~\ref{thm:pencils}(b)]
Fix two rational coordinates among $(c,t,R)$ and consider the remaining rational coordinate line. Over the open set where $F$ has seven distinct nonzero roots, the ordered cover is finite \'etale (hence normal), so any rational value at which $F$ splits into seven distinct nonzero rational roots lifts to a rational point on one of the finitely many smooth projective geometric components of the Galois closure of the moving roots (after removing any constant factors of $F$ along the line). By Faltings' theorem \cite{Faltings1983} applied over the number fields of definition of these components, it suffices to show that every moving Galois closure has geometric genus $g\ge 2$ whenever the line admits at least one simple splitting with nonzero roots (which forces $R\ne 0$ on a $t$- or $c$-line, and excludes $t=t_0$ or $R=6144$ when constant).

We use two elementary Galois Riemann--Hurwitz tests over $\PP^1_{\CC}$. First, a Galois cover of $\PP^1$ of genus~$0$ has either two equal branch indices (cyclic group) or three branch indices with reciprocal sum $>1$; hence a branch index~$6$ restricts $|G|\in\{6,12\}$, and a branch index~$4$ restricts $|G|\in\{4,8,24\}$. Second, on a Galois cover of genus~$1$, the action on $H^0(\Omega^1)$ has cyclic image of order dividing $2,3,4,$ or $6$ (acting on a rank-$2$ period lattice) with abelian translation kernel; every point stabilizer (in particular, every inertia group) injects into this cyclic multiplier group because a nonzero translation has no fixed point. As an immediate consequence, the Galois closure of a connected degree-$7$ cover of $\PP^1$ (whose Galois group is a faithful transitive subgroup of $S_7$) possessing an inertia element of order~$4$ cannot have genus $0$ or $1$: $28\mid |G|$ excludes genus~$0$, while in genus~$1$ the normal translation kernel would be nontrivial, hence transitive by primitivity, hence regular of order~$7$, whose normalizer in $S_7$ has order~$42$ and contains no element of order~$4$.

\emph{Case 1: Vary $t$ (fixed $c,R\in\QQ$, $R\ne 0$).} Since $\partial F/\partial t=-U^2A_R(U)/512$ and $F(0)=2R\ne 0$, note first that at $R=6144$ we have $d|_{R=6144}=27\cdot 128(c-c_0)^2/512\ge 0$, whence $\disc_U(F)=-2^{-44}d\Delta^2\le 0$ for every real $t$, making seven distinct real roots impossible. Thus $R\notin\{0,6144\}$, $A_R$ is separable, and the poles of $t(U)$ before cancellation have partition $(3,2,1,1)$. Common roots of $A_R$ and $Q_c$ cancel at most $k\le 2$ simple poles, leaving a moving rational map of degree $7-k\in\{5,6,7\}$ with infinity inertia of type $(3,2)$, containing a single transposition (its cube) and a single $3$-cycle (its square). In prime degrees $5,7$ the group is $S_5$ or $S_7$; in degree~$6$, pair blocks are impossible (by the single $3$-cycle), and if there are two blocks of size~$3$, the internal transposition and its conjugates under the transitive block stabilizer generate $S_3$ on each block. In every case $|G|>12$ and the $3$-cycle lies in $[G,G]$, ruling out genera $0$ and $1$. (On $T_0$ with fixed $c\ne -22$, the same argument applies; $c=-22$ forces a repeated root at $U=-3$.)

\emph{Case 2: Vary $R$ (fixed $c,t\in\QQ$).} Here $\partial F/\partial R=B_t(U)/512$. Suppose first $t\notin\{0,t_0\}$, so $B_t$ is separable of degree~$3$ and fixed roots of $F$ are precisely the common roots of $B_t$ and $Q_c$.
\begin{itemize}
\item \emph{Zero fixed roots:} the moving degree is~$7$ with infinity inertia a single $4$-cycle (from $\deg F-\deg B_t=4$), which excludes genera $0$ and $1$ by the degree-$7$ order-$4$ lemma above.
\item \emph{One fixed root $x$:} necessarily $x\in\QQ^\times$ (the unique common root of two rational polynomials), forcing $t=512(x-2)/x^3$ and $c=-2x^2-4x-16/x-192/x^2$. After this substitution, $\Res_R(\Delta,d)$ factors up to a nonzero constant as
\[
  x^{-23}(x-3)^{14}(x+2)^2(3x+16)^6(x^2+6x-2)^2(3x^2+8x-96)^3(x^3-2x^2-16x+64),
\]
whose sole rational zeros are $x\in\{3,-2,-16/3\}$ ($x=3$ forces $d=0$ identically). Away from these three values, $d=0$ (linear in $R$ with nonzero slope since $t\ne t_0$) gives a simple transposition on the moving sextic (any collision with the fixed root would contribute valuation $\ge 2$ to the discriminant). The moving sextic group is transitive with a transposition and an infinity $4$-cycle: if primitive, it is $S_6$; blocks of size~$3$ are impossible (a $4$-cycle fixes two letters); blocks of size~$2$ yield all three block flips by conjugation and $S_3$ on blocks (from the $4$-cycle), giving the full wreath product $C_2\wr S_3$ of order~$48$. Both $S_6$ and $C_2\wr S_3$ are generated by involutions (abelianization exponent~$2$, forbidding order-$4$ inertia in genus~$1$) and have order $>24$ (forbidding genus~$0$).

At $x=-2$ ($c=-40,t=256$), the moving sextic has finite ramification partitions $(5,1)$ at $R=-256$ and $(4,1,1)$ at $R=5994$; at $x=-16/3$ ($c=-1415/36,t=99/4$), it has partition $(3,2,1)$ (order~$6$) at $R=-1568/3$. Combined with the infinity $4$-cycle, both exclude genera $0$ and $1$.
\item \emph{Two or more fixed roots:} if the third root of $B_t$ is $x$, the other two satisfy $U^2+xU+2x^2/(2-x)=0$. Dividing $Q_c$ by this quadratic and taking the resultant of its two remainder coefficients in $c$ gives $8x(x-4)(x+6)=0$. Here $x=0$ is impossible, $x=-6$ gives the excluded singular cubic $t=t_0$, and $x=4$ yields $(c,t)=(-60,16)$ with the two irrational fixed roots of $U^2+4U-16$ (already forbidding rational splitting; geometrically the moving quintic has a transposition at $R=6624$, hence group $S_5$).
\end{itemize}
If $t=t_0$, then $B_{t_0}=\frac{512}{27}(U+6)(U-3)^2$, and $d|_{t=t_0}=27\cdot 128(c-c_0)^2/512\ge 0$, which again yields $\disc_U(F)\le 0$ for all real $R$, excluding simple real splitting. Finally, if $t=0$, then $B_0=-512(U-2)$ is linear. For $c\ne -72$ ($Q_c(2)=4(c+72)$), the map has degree~$7$ with infinity cycle type $(6,1)$; $\Res_R(\Delta,d)|_{t=0}$ has rational zeros $c\in\{-58,-1022/9\}$. Elsewhere $d=0$ gives a transposition, hence $S_7$. At $c=-58$ the fiber $R=6156$ gives a $4$-cycle (partition $(4,1,1,1)$); at $c=-1022/9$ the fiber $R=83968/3$ gives type $(3,2,1,1)$ (whose cube is a transposition, yielding $S_7$). At $c=-72$, cancelling $U-2$ leaves a degree-$6$ polynomial map with infinity index~$6$ and three distinct finite branch values $R\in\{7731,6400,-32000/27\}$, where already $5/6+3\cdot(1/2)>2$ forces $g\ge 2$.

\emph{Case 3: Vary $c$ (fixed $t,R\in\QQ$, $R\ne 0$).} Setting $w=Q_c(U)$, the relation $F(U;c,t,R)=0$ is birational to the normalization $Y$ of $w^2=A_R(U)B_t(U)/128$ via $c=(w-Q_0(U))/U^2$. Because $R\notin\{0,6144\}$ (as in Case~1), $A_RB_t$ has odd degree $5$ or $3$ (the latter when $t=0$), so removing any square factors leaves a squarefree polynomial of odd degree $5$, $3$, or $1$ (for example at $(t,R)=(0,6400)$, $A_RB_t/128=-1024(U-2)^2(2U-9)$ has linear squarefree part and gives a simple septic at $c=0$). In all three degrees, $Y$ is connected with a single point $\infty$ above $U=\infty$ where $\ord_\infty U=-2$ and $\ord_\infty Q_0=-8<\ord_\infty w$ (retaining the original function $w$ on $Y$, whose pole order is $5$ or $3$), giving pole order~$4$ for $c$ at $\infty$. Above $U=0$, $A_R(0)B_t(0)/128=192^2$ splits into $(0,-192)$ (where $w-Q_0(0)=-384\ne 0$, giving pole order~$2$) and $O_+=(0,192)$ (where $(w-Q_0)(w+Q_0)=-4UF|_{c=0}$ has simple zero at $U=0$ since $F(0)=2R\ne 0$, giving pole order~$1$). Thus $c:Y\to\PP^1$ is a connected degree-$7$ cover with infinity pole partition $(4,2,1)$, whose inertia generator has cycle type $(4)(2)(1)$ and order~$4$; by the degree-$7$ order-$4$ lemma above, its Galois closure has genus $g\ge 2$.
\end{proof}

\section{General type of the boundary surface \texorpdfstring{$T_0$}{T0}}\label{sec:surface-kodaira}

This section and Section~\ref{sec:kodaira} establish Theorem~\ref{thm:kodaira}. All valuations $\nu$ are geometric divisorial valuations on a smooth projective model of the indicated variety over $\CC$, normalized to have value group $\ZZ$, and extended rationally to finite algebraic extensions of the function field.

\subsection{Log-order scaling and the two fundamental estimates}\label{subsec:val-lemmas}

Let $X\to\AAsp^r$ ($r\in\{2,3\}$) be the finite normalization of the affine coefficient space $\AAsp^r$ in the relevant function field (in characteristic zero; over the discriminant complement the open distinct-root cover is finite \'etale), with coordinate volume form $\Omega$ (either $dc\wedge dt$ or $dR\wedge dc\wedge dt$) and branch polynomial $p$ in $t$. For a normalized divisorial valuation $\nu$ on $X$, set
\[
  A_\nu = 1 + \ord_\nu(\Omega), \qquad L_\nu = A_\nu - \tfrac{1}{2}\nu(p),
\]
where $\Omega$ denotes the pullback of the base volume form to $X$. Because $\nu$ has value group $\ZZ$, $A_\nu\in\ZZ$ and $L_\nu\in\frac{1}{2}\ZZ$.

\begin{lemma}[Log-order scaling and triangular subtraction]\label{lem:log-order}
\leavevmode
\begin{enumerate}
\item[(a)] If $\nu'$ is a normalized divisorial valuation extending $\nu$ on a finite cover of ramification index $e$, then $1+\ord_{\nu'}(\Omega)=e(1+\ord_\nu(\Omega))$.
\item[(b)] For any nonzero rational functions $z_1,\dots,z_r$ on $X$ whose wedge $dz_1\wedge\dots\wedge dz_r$ equals $\Omega$ up to a nonzero constant or valuation unit, $A_\nu\ge\sum_{i=1}^r \nu(z_i)$. Moreover, in triangular coordinates $(z_1,\dots,z_r)$ with $dz_1\wedge\dots\wedge dz_r=\Omega$, subtracting from $z_k$ an algebraic function $\beta_k$ of $z_1,\dots,z_{k-1}$ preserves the wedge product on a finite extension, yielding $A_\nu\ge \sum_{k=1}^r \nu(z_k-\beta_k)$ even when $\nu(z_k-\beta_k)\in\QQ$ is fractional.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} By finiteness and preservation of residue transcendence degree, $\nu$ restricts (up to scaling) to a divisorial valuation on the base. At the generic points of the centers on normal models, a separating residue transcendence basis downstairs stays separating upstairs (in characteristic zero) and together with a uniformizer $\pi$ gives a basis of differentials. Pulling back $\pi_{\mathrm{base}}=u\pi^e$ gives $d\pi_{\mathrm{base}}/\pi_{\mathrm{base}}=e\,d\pi/\pi+du/u$, scaling the log order $1+\ord(\Omega)$ by exactly $e$.

\emph{(b)} Writing $z_i=\pi^{m_i}u_i$ with $\nu(u_i)=0$, expanding $dz_i=\pi^{m_i}(m_iu_i\frac{d\pi}{\pi}+du_i)$ shows that at most one factor in $dz_1\wedge\dots\wedge dz_r$ can contribute $d\pi/\pi$; hence $\ord_\nu(\Omega)=\ord_\nu(dz_1\wedge\dots\wedge dz_r)\ge (\sum m_i)-1$. If $\beta_k$ is algebraic over $\CC(z_1,\dots,z_{k-1})$, separability in characteristic zero implies $d\beta_k$ lies in the span of $dz_1,\dots,dz_{k-1}$ on a common finite extension, leaving $\Omega=dz_1\wedge\dots\wedge dz_r=d(z_1-\beta_1)\wedge\dots\wedge d(z_r-\beta_r)$ unchanged. Applying the inequality upstairs and dividing both sides by $e$ via part~(a) yields $A_\nu\ge\sum_{k=1}^r\nu(z_k-\beta_k)$.
\end{proof}

\begin{lemma}[Contact and discriminant bounds]\label{lem:val-bounds}
Write $p(t)=\ell\prod_{i=1}^n (t-\tau_i)$ ($n\in\{4,5\}$) over an algebraic closure, with $h_0=\nu(\ell)$, sorted contacts $k_1\le\dots\le k_n$ of $\nu(t-\tau_i)$, and $D_*=\nu(\disc_t p)$. If $B_0$ is the sum of the chosen preceding coordinate contact valuations from Lemma~\ref{lem:log-order}(b), then
\begin{equation}\label{eq:val-contact}
  L_\nu \;\ge\; B_0 + k_n - \frac{1}{2}\Big(h_0 + \sum_{i=1}^n k_i\Big),
\end{equation}
and
\begin{equation}\label{eq:val-disc}
  L_\nu \;\ge\; \begin{cases}
    B_0 - D_*/12, & n=4,\\
    B_0 - D_*/12 + (h_0+k_1)/6, & n=5.
  \end{cases}
\end{equation}
The difference between the right-hand sides of~\eqref{eq:val-contact} and~\eqref{eq:val-disc} equals
\[
  \frac{D_* - D_{\min}}{12} + \frac{3(k_n-k_{n-1}) + (k_{n-1}-k_{n-2})}{6} \;\ge\; 0,
\]
where $D_{\min}=(2n-2)h_0+2\sum_{i=1}^n (n-i)k_i\le D_*$. In particular, equality in~\eqref{eq:val-disc} forces $k_{n-2}=k_{n-1}=k_n$ and $\nu(\tau_i-\tau_j)=k_i$ for all $1\le i<j\le n$. Moreover, whenever $h_0=0$, all $k_i\ge 0$, and at most two contacts are positive,~\eqref{eq:val-contact} already gives $L_\nu\ge B_0$.
\end{lemma}

\begin{proof}
Subtracting a closest root $\tau_n$ in Lemma~\ref{lem:log-order}(b) gives $A_\nu\ge B_0+k_n$, yielding~\eqref{eq:val-contact}. By the ultrametric inequality, $\nu(\tau_i-\tau_j)\ge\min(\nu(t-\tau_i),\nu(t-\tau_j))=k_i$ for $i<j$, so $D_*=(2n-2)h_0+2\sum_{i<j}\nu(\tau_i-\tau_j)\ge D_{\min}$. The displayed algebraic identity for the difference between~\eqref{eq:val-contact} and~\eqref{eq:val-disc} holds identically for $n=4,5$ and immediately implies~\eqref{eq:val-disc} and its equality conditions. If $h_0=0$ and $k_1=\dots=k_{n-2}=0\le k_{n-1}\le k_n$, then $k_n-\frac{1}{2}(k_{n-1}+k_n)=\frac{1}{2}(k_n-k_{n-1})\ge 0$.
\end{proof}

\begin{lemma}[Generic prime-divisor case]\label{lem:codim1}
Suppose $\nu$ has an affine center on $\AAsp^r$ (all $r$ coordinates are integral under $\nu$), the first $r-1$ coordinates have algebraically independent residues under $\nu$, and $p$ is generically reduced along every component of $p=0$ dominating those $r-1$ coordinates. Then either the base center lies outside $p=0$ (giving $L_\nu\ge 1$), or it is the generic point of a simple horizontal component of $p=0$, where $L_\nu=e/2$ for the ramification index $e$ of $\nu$ over that component. In particular, if generic inertia over every horizontal component of $p=0$ acts without fixed points on cosets of $\Gamma$ and has order~$2$, then $e=2$ and $L_\nu=1$.
\end{lemma}

\begin{proof}
If the $r$-th residue were also algebraically independent over the preceding $r-1$ residues, $\nu$ would be trivial on the rational base and hence on its finite extension. Because all coordinates are integral under $\nu$, the base center on $\AAsp^r$ is a prime divisor dominating the first $r-1$ coordinates. Above the smooth generic point of such a prime divisor on $\AAsp^r$, pulling back the coordinate volume form gives $A_\nu=e$; away from $p=0$, $\nu(p)=0$ gives $L_\nu=e\ge 1$, while along a simple component of $p=0$, $\nu(p)=e$ gives $L_\nu=e-e/2=e/2$.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:kodaira}(a): $\kappa(T_0)=2$}{5(a): kappa(T0)=2}}\label{subsec:surface-proof}

Take $\Omega=dc\wedge dt$ and $p_4=d_6\Delta_6$ ($n=4$) on $T_0$. The leading $t$-coefficient of $p_4$ is a nonzero constant ($h_0=0$), and its $t$-discriminant factors exactly as
\[
  \disc_t(p_4) = 1889568(c-626)^4(c+22)(c+24)^5(3c-184)^3(3c+58)^2(3c+122)^6.
\]
We prove that for every normalized divisorial valuation $\nu$ on $T_0$,
\begin{equation}\label{eq:surf-margin}
  L_\nu \;\ge\; 1 + \frac{\max(0,-\nu(c),-\nu(t))}{100}.
\end{equation}

\emph{Case 1: $c,t$ bounded ($\nu(c)\ge 0$, $\nu(t)\ge 0$).} If the residue of $c$ is transcendental, Lemma~\ref{lem:codim1} applies because $p_4$ is generically reduced and generic inertia over $p_4=0$ on $T_0$ is a transposition or double transposition (Proposition~\ref{prop:monodromy}), giving $e=2$ and $L_\nu\ge 1$. If $c$ has constant residue $c_0$, let $a=\nu(c-c_0)\ge 1$. For $c_0\ne -122/3$, the multiplicity of $c-c_0$ in $\disc_t(p_4)$ is at most~$5$, so~\eqref{eq:val-disc} gives $L_\nu\ge a-5a/12=7a/12>1/2$; since $L_\nu\in\frac{1}{2}\ZZ$, this rounds up to $L_\nu\ge 1$. At $c_0=-122/3$, $\disc_t(\Delta_6)|_{c=-122/3}\ne 0$, so $\Delta_6$ has three distinct $t$-roots; at most one root of $\Delta_6$ can approach the linear root of $d_6$, so at most two contacts are positive and Lemma~\ref{lem:val-bounds} gives $L_\nu\ge a\ge 1$.

\emph{Case 2: $c$ bounded and $m=-\nu(t)>0$.} All four $t$-roots of $p_4$ are integral, so $k_1=\dots=k_4=-m$, and~\eqref{eq:val-contact} gives $L_\nu\ge m$. On the Newton polygon of $F_6(U;c,t)=0$ with $t=yh^{-m}$ ($y\ne 0$), the top face $X^6-yX^3$ (under $U=Xh^{-m/3}$) produces three roots of pole order $m/3$. Because all six roots belong to the function field of $T_0$, $3\mid m$, so $m\ge 3$ and $L_\nu-1\ge m-1\ge m/100$.

\emph{Case 3: $q=-\nu(c)>0$ (with $m=\max(0,-\nu(t))$).} Here $D_*=-21q$ and $B_0=-q$, so~\eqref{eq:val-disc} gives $L_\nu\ge -q+21q/12=3q/4$. Setting $c=h^{-2}$ and evaluating $p_4$ at $t=yh^{-4}$, $yh^{-3}$, $yh^2$ yields initial faces $-243y^3(48y-1)/4$, $9y(27y^2-32)/4$, and $-72(y+1024)$, showing that the four $t$-roots of $p_4$ have pole orders $2q$, $3q/2$, $3q/2$, and $-q$. If $m>2q$, all four contacts equal $-m$ and~\eqref{eq:val-contact} gives $L_\nu\ge -q+m$. If $q=1$ and $m=2$, the top face $X^6-yX^3$ of $F_6$ yields roots of pole order $2/3\notin\ZZ$, impossible on $T_0$; if $q=1$ and $m\le 1$, scaling $c=h^{-2}$ and $U=Xh^{-1}$ yields the face $X^2(X^2+1/2)^2$, whose nonzero roots force four roots of pole order $1/2\notin\ZZ$, again impossible on $T_0$. Thus either $q\ge 2$ and $m\le 2q$ (giving $L_\nu-1\ge 3q/4-1\ge 2q/100\ge m/100$), or $q\ge 1$ and $m\ge 2q+1$ (giving $L_\nu-1\ge m-q-1\ge m/100$).

Finally, on any smooth projective model $\widetilde{T}_0$ of $T_0$, the rational section $\Phi=\Omega^{\otimes 2}/p_4$ of $\omega_{\widetilde{T}_0}^{\otimes 2}$ satisfies $\ord_\nu(\Phi)=2\ord_\nu(\Omega)-\nu(p_4)=2(L_\nu-1)\ge 2M/100$, where $M=\max(0,-\nu(c),-\nu(t))$. For every $n\ge 1$ and every pair $(i,j)\in\ZZ_{\ge 0}^2$ with $i+j\le\lfloor n/100\rfloor$, the rational section $c^it^j\Phi^{\otimes n}$ has nonnegative valuation at every prime divisor of $\widetilde{T}_0$ and hence extends to a global regular section in $H^0(\widetilde{T}_0,\omega_{\widetilde{T}_0}^{\otimes 2n})$ by normality. Algebraic independence of $c,t$ supplies $\binom{\lfloor n/100\rfloor+2}{2}\asymp n^2$ linearly independent pluricanonical sections, proving $\kappa(T_0)=2$. \qed

\section{General type of the threefold quotients \texorpdfstring{$T/\Gamma$}{T/Gamma} and \texorpdfstring{$Z$}{Z}}\label{sec:kodaira}

Let $\Gamma\in\{1,C_7,D_7,F_{21}\}\le S_7$ and work on a smooth projective model $\widetilde{X}$ of $T/\Gamma$. Notice that these four subgroups have orders $1,7,14,21$, so none contains a transposition, a double transposition (see Table~\ref{tab:rh-table}), or any element of order divisible by~$6$. Set
\[
  \Omega = dR\wedge dc\wedge dt, \qquad p_5 = d\Delta, \qquad f_2 = R+384c+15616, \qquad
  \Psi = \frac{f_2\,\Omega^{\otimes 4}}{p_5^2}.
\]
Because $\ord_\nu(\Psi)=4\ord_\nu(\Omega)-2\nu(p_5)+\nu(f_2)=4\big(L_\nu+\nu(f_2)/4-1\big)$, we prove that every normalized divisorial valuation $\nu$ on $T/\Gamma$ satisfies
\begin{equation}\label{eq:threefold-margin}
  L_\nu + \frac{1}{4}\nu(f_2) - 1 \;\ge\; \frac{M}{100}, \qquad M = \max\big(0,\,-\nu(R),\,-\nu(c),\,-\nu(t)\big).
\end{equation}

\subsection{Projection discriminant and exhaustive finite cluster decomposition}\label{subsec:clusters}

The leading $t$-coefficient of $p_5=d\Delta$ is $\frac{27\cdot 14155776}{512}R(R-6144)$. Direct computation verifies $\disc_t(p_5)=\disc_t(\Delta)\Res_t(\Delta,d)^2$ and yields the exact prime factorization
\[
  \disc_t(p_5) = 195689447424\,\prod_{i=0}^5 f_i(R,c)^{w_i},
\]
with weights $(w_0,\dots,w_5)=(4,5,6,2,2,3)$, $c$-degrees $(1,1,1,2,3,4)$, nonzero constant leading coefficients in $c$ for all six factors (total weighted $c$-degree $\sum w_i\deg_c f_i=37$), and
\begin{align*}
  f_0 &= R+9c-5634, & f_1 &= -R+16c+384, & f_2 &= R+384c+15616,
\end{align*}
while $f_3,f_4,f_5$ are primitive irreducible polynomials of $c$-degrees $2,3,4$ (explicitly printed by \texttt{verify\_paper.py}; note $f_3$ is the exact factor in $\Res_U(F,A_R)=2f_3^2$).

To classify all finite coincident clusters of the $12$ $c$-roots $\beta$ of $\prod_{i=0}^5 f_i$ without numerical root-finding, we compute all $6$ discriminants $\disc_c(f_i)$ and all $15$ resultants $\Res_c(f_i,f_j)$ ($i<j$), take every irreducible $R$-factor $\mu(R)$ occurring in any of them, and over the residue field $\QQ[R]/(\mu(R))$ compute the squarefree decompositions of $f_0,\dots,f_5$ in $c$ and iteratively split all pairwise gcds. This accounts for all $12$ roots counting multiplicity on every critical fiber. Two simple factors meeting alone weigh at most $5+6=11$. Table~\ref{tab:clusters} lists every finite fiber carrying a multiple root or at least three meeting factors.

\begin{table}[t]
\centering
\caption{Complete classification of finite critical fibers of $\disc_t(p_5)$ with a multiple root or $\ge 3$ meeting factors (superscripts denote $c$-multiplicities).}
\label{tab:clusters}
\begin{tabular}{@{}llr@{}}
\toprule
Condition on $R$ & Coincident factors ($c$-center) & Total weight \\
\midrule
$R=0$ & $f_3^2,\,f_4^2,\,f_5^3$ at $c=-22$ & $17$ \\
$R=-256$ & $f_1,\,f_2,\,f_3,\,f_5$ at $c=-40$ & $16$ \\
$R=6144$ & $f_0,\,f_2,\,f_3^2,\,f_4^3,\,f_5$ at $c=-170/3$ & $23$ \\
$R=144$ & $f_1,\,f_4^2$ at $c=-15$ & $9$ \\
$R=8019$ & $f_0,\,f_4,\,f_5$ at $c=-265$ & $9$ \\
$R=-1568/3$ & $f_2,\,f_3,\,f_4$ at $c=-1415/36$ & $10$ \\
$R^2-6144R+10240000=0$ & $f_3,\,f_5^2$ & $8$ \\
$R^2-7424R+10240000=0$ & $f_5^2$ & $6$ \\
\bottomrule
\end{tabular}
\end{table}

Thus the \emph{only} finite clusters of weight $\ge 12$ are $(R,c)=(0,-22)$, $(-256,-40)$, and $(6144,-170/3)$. Computing the Puiseux initial faces $R=R_0+h^i$, $c=c_0+xh^j$ at these three points yields:
\begin{itemize}
\item At $(0,-22)$ (weight~$17$): at scale $j/i=1/2$, the nonzero initial faces are $x^2+25/216$ (weight~$2$ per root) and $x^2-9/32$ (weight~$2$ per root), separating $4$ roots of total weight~$8$ and leaving a cluster of weight~$9$.
\item At $(-256,-40)$ (weight~$16$): at scale $1$, the slopes are $x=1/16$ (weight~$10$) and $x=-1/384$ (weight~$6$).
\item At $(6144,-170/3)$ (weight~$23$): at scale $1/2$, $x^2-3125/864$ (weight~$2$ per root) separates weight~$4$; at scale $1$, the remaining weight~$19$ splits into three slopes $x=-1/9$ (weight~$4$), $x=-131/2304$ (weight~$4$, from $f_3^2$), and $x=-1/384$ (weight~$11$, containing $f_2$). Moreover, substituting $R=6144+h^2$, $c=c_0-\frac{131}{2304}h^2+xh^3$ into $f_3$ gives the order-$6$ face $\frac{16}{9}(8153726976x^2-25)$, showing that the two roots of $f_3$ separate cleanly at order $3/2$ with nonzero distinct coefficients.
\end{itemize}

\subsection{Finite centers}\label{subsec:finite-centers}

Assume $R,c,t$ are all integral ($\nu(R),\nu(c),\nu(t)\ge 0$, so $M=0$ and $\nu(f_2)\ge 0$). Choose the first coordinate contact $a=\nu(R-R_0)$ if $R$ has constant residue $R_0$, or $a=0$ if the residue of $R$ is transcendental. Let $b=\max_\beta\nu(c-\beta)$ over the $12$ $c$-roots $\beta$ (including $0$ or an auxiliary center algebraic over $R$ whenever helpful), so $B_0=a+b$ in Lemma~\ref{lem:val-bounds}. For a closest center $\beta_0$, maximality of $b$ and the ultrametric inequality give $\nu(c-\beta)\le\min(b,\nu(\beta-\beta_0))$ for every other root $\beta$, so $D_*=\sum_\beta w_\beta\nu(c-\beta)$ grows with $b$ at a rate bounded by the total weight of the cluster remaining within distance $b$.

\emph{Subcase A: transcendental residue of $R$ ($a=0$).} Here $h_0=0$ and all $12$ roots $\beta$ are distinct and unramified in the residue field. If the residue of $c$ is transcendental over the residue field generated by $R$ over $\CC$ ($b=0$), Lemma~\ref{lem:codim1} gives $L_\nu\ge 1$ since $p_5$ is generically reduced and neither a transposition nor a double transposition lies in $\Gamma$. If the residue of $c$ is algebraic over that of $R$, lifting it via its separable minimal polynomial in the henselization gives integral contact $b\ge 1$; at most one factor $f_i$ vanishes at this lift. For $w_i\le 5$,~\eqref{eq:val-disc} gives $L_\nu\ge b-5b/12=7b/12$, rounding up to $L_\nu\ge 1$ by half-integrality. For $f_2=0$ ($w_2=6$), $\disc_t(\Delta)|_{f_2=0}\not\equiv 0$ (verified symbolically), so $\Delta$ has $4$ distinct $t$-roots and at most $2$ contacts among the $5$ roots of $p_5$ can be positive; Lemma~\ref{lem:val-bounds} gives $L_\nu\ge b\ge 1$.

\emph{Subcase B: finite constant residue $R_0$ ($a=\nu(R-R_0)\ge 1$).} Because all coefficients of $p_5$ are integral, every $t$-root has valuation $\ge -h_0$, so $h_0+k_1\ge 0$.
\begin{itemize}
\item At any ordinary cluster (weight $\le 11$), $D_*\le 11b$ and~\eqref{eq:val-disc} gives $L_\nu\ge a+b-11b/12=a+b/12\ge 1$.
\item At $(0,-22)$, $D_*$ grows at rate $\le 17$ for $b\le a/2$ and $\le 9$ for $b\ge a/2$, so $L_\nu\ge a+b-D_*/12$ achieves its minimum at $b=a/2$, where $L_\nu\ge a+\frac{a}{2}-\frac{17a}{24}=\frac{19}{24}a>1/2$, rounding to $L_\nu\ge 1$.
\item At $(-256,-40)$, $D_*$ grows at rate $\le 16$ for $b\le a$ and $\le 10$ for $b\ge a$, giving minimum at $b=a$ of $L_\nu\ge 2a-\frac{16a}{12}=\frac{2}{3}a>1/2$, rounding to $L_\nu\ge 1$.
\item At $(6144,-170/3)$, set $h=R-6144$. For $b\le a/2$, $D_*\le 23b$, giving $L_\nu\ge a-11b/12\ge 13a/24>1/2$, so $L_\nu\ge 1$. For $b\ge a/2$, we have $\nu(c-c_0)\ge a/2$, so the $d$-root $t_0-128(c-c_0)^2/h$ and all four roots of $\Delta$ (which has unit leading coefficient at $R=6144$) are integral. Thus $h_0=a$ and $k_1\ge 0$, so $(h_0+k_1)/6\ge a/6$. By the Puiseux data of Section~\ref{subsec:clusters}, $D_*\le 2a+19b$ on $[a/2,a]$ and $D_*\le 21a+11(b-a)$ on $[a,\infty)$, giving
\[
  L_\nu \ge \begin{cases}
    a+b - \frac{2a+19b}{12} + \frac{a}{6} = a - \frac{7}{12}b, & a/2\le b\le a,\\
    a+b - \frac{21a+11(b-a)}{12} + \frac{a}{6} = \frac{a}{3} + \frac{b}{12}, & b\ge a.
  \end{cases}
\]
The minimum at $b=a$ is $L_\nu\ge 5a/12$, which exceeds $1/2$ (hence $L_\nu\ge 1$) for all $a\ge 2$.
\end{itemize}

It remains to analyze $(6144,-170/3)$ with $a=1$ and $b>1/2$. Since $\nu(c-c_0)$ is an integer exceeding $1/2$, we have $\nu(c-c_0)\ge 1$ and $b\ge 1$. Note $L_\nu\ge 5/12$ already forces $L_\nu\ge 1/2$ by half-integrality.
\begin{enumerate}
\item If $\nu(f_2)\ge 2$, then $L_\nu+\nu(f_2)/4\ge 1/2+1/2=1$.
\item If $\nu(f_2)\le 1$, the slope $-1/384$ is excluded. If $(c-c_0)/h$ matches either weight-$4$ slope ($-1/9$ or $-131/2304$), then $b\ge 3/2$ (by integrality for the linear factor $f_0$, or by the exact order-$3/2$ next face of $f_3$), and the rate of growth of $D_*$ beyond $b=1$ drops from $11$ to $4$, giving $L_\nu\ge 5/12 + \frac{2}{3}(b-1)\ge 3/4>1/2$, hence $L_\nu\ge 1$.
\item If $(c-c_0)/h$ has any other constant residue $x_0$, subtracting the linear approximation $c_0+x_0h$ improves $B_0$ to $\ge 3$ while $D_*=21$, giving $L_\nu\ge 3-21/12+1/6=17/12>1$.
\item Finally, suppose $a=b=1$ and $x=(c-c_0)/h$ has transcendental residue. At $(6144,c_0)$, $\Delta=\frac{2^{30}}{243}(t+444)(27t-512)^3$, so three roots of $\Delta$ approach $t_0=512/27$ and one stays at $-444$. Setting $t=t_0+yh$, the $h^3$-coefficient of $\Delta$ is
\[
  -\frac{819200000}{2187}(768x-1152y+1)^2(2304x-81y+128),
\]
while the $d$-root has distinct slope $-128x^2$. Putting $s=(768x+1)/1152$ and substituting $h=H^2$, $t=t_0+sH^2+yH^3$ into $\Delta$ yields the exact order-$8$ face
\[
  -\frac{2500000}{19683}(2304x+131)\big((384x+1)^3 + 3822059520\,y^2\big),
\]
showing that the two roots with double slope $s$ separate cleanly at order $3/2$ with nonzero distinct coefficients (accounting for $D_*=8+2(5+3/2)=21$). Now test the contacts of $t$:
\begin{itemize}
\item if $t$ misses $t_0$ mod $\pi$, at most one contact is positive and~\eqref{eq:val-contact} gives $L_\nu\ge 2-1/2=3/2$;
\item if $t$ matches a simple slope ($-128x^2$ or $(2304x+128)/81$), the contacts are $(0,1,1,1,k_5)$ with $k_5\ge 2$ (by integrality), so~\eqref{eq:val-contact} gives $L_\nu\ge 2+k_5-\frac{1}{2}(4+k_5)=k_5/2\ge 1$;
\item if $t$ matches the double slope $s$, then $\nu(t-t_0-sh)\ge 2$ by integrality, so neither of the two roots at $t_0+sh\pm \alpha h^{3/2}$ can be approached closer than $3/2$; hence the contacts are $(0,1,1,3/2,3/2)$, $\nu(p_5)=1+5=6$, and Lemma~\ref{lem:log-order}(b) gives $A_\nu\ge 2+3/2=7/2$, which rounds up by integrality of $A_\nu\in\ZZ$ to $A_\nu\ge 4$, yielding $L_\nu=A_\nu-3\ge 1$;
\item if all four clustered contacts equal $1$ (so $y=(t-t_0)/h$ misses all three slopes), expanding $F(3+V)$ gives constant and linear terms both equal to $\frac{27}{512}h^2(128x^2+y)$, $V^2$ and $V^3$ coefficients divisible by $h$, and unit $V^4$ coefficient $\frac{15625}{27}$; the first Newton segment has length~$4$ and slope $-1/2$, forcing denominator~$2$ in root valuations. Simultaneously, $F(-16/3+V)$ has constant term $\frac{1250}{729}h(768x-1152y+1)+O(h^2)$ and unit $V^3$ coefficient, forcing denominator~$3$. Hence the ramification index on adjoining all roots over $T/\Gamma$ is divisible by~$6$. Since tame inertia is cyclic and injects into $\Gamma$, and no $\Gamma\in\{1,C_7,D_7,F_{21}\}$ contains an element of order divisible by~$6$, this case is impossible.
\end{itemize}
\end{enumerate}

\subsection{Poles at infinity and completion of the proof of Theorem~\texorpdfstring{\ref{thm:kodaira}}{5}}\label{subsec:poles}

Put $q=\max(0,-\nu(c))$, $m=\max(0,-\nu(t))$, and $P=-\nu(R)>0$ when $R$ has a pole.

\emph{Case 1: Bounded $R$ ($\nu(R)\ge 0$, with $a\ge 0$ as above).} Note $h_0\le a$.
\begin{itemize}
\item If $q=0$ and $m>0$, then $\nu(f_2)\ge 0$ and at most one $t$-root of $p_5$ can have a pole: away from $R=0,6144$ all $t$-roots are integral; at $R=6144$ only the linear factor $d$ can have a pole; near $R=0$, the quartic leading coefficient of $\Delta$ has valuation $a$ while $\Delta|_{R=0}=2^{26}(c+22)^2\Delta_6$ has cubic leading coefficient of valuation $2\nu(c+22)$ and all lower ones of valuation $\ge 2\nu(c+22)$ (permitting at most one pole if $2\nu(c+22)<a$, and zero poles if $2\nu(c+22)\ge a$ after dividing by $\pi^a$). Thus $k_1,k_2,k_3\le -m$ and $k_5\ge k_4$, so~\eqref{eq:val-contact} gives $L_\nu\ge a+3m/2-h_0/2\ge a/2+3m/2$, yielding margin $L_\nu-1\ge a/2+3m/2-1\ge m/100$ for all $m\ge 1$.
\item If $q>0$, all $12$ $\beta$'s are integral, so $D_*=-37q$, and $\nu(f_2)\ge -q$. Because the coefficient of $t^{5-i}$ in $p_5$ has $c$-degree at most $2i$, every $t$-root has pole order at most $2q+h_0$. If $m\le 2q+h_0$, then $h_0+k_1\ge -2q$ (even when $h_0=a$ is large), so~\eqref{eq:val-disc} gives $L_\nu\ge a-q+37q/12-2q/6=a+7q/4$, and subtracting the multiplier cost $q/4$ leaves $L_\nu+\nu(f_2)/4-1\ge a+3q/2-1\ge (2q+a)/100\ge M/100$. If $m>2q+h_0$, all five contacts equal $-m$ and~\eqref{eq:val-contact} gives $L_\nu\ge a-q+3m/2-h_0/2\ge a/2-q+3m/2$; subtracting $q/4$ leaves $a/2-5q/4+3m/2-1\ge m/100$ since $m\ge 2q+1$.
\end{itemize}

\emph{Case 2: Unbounded $R$ ($P=-\nu(R)\ge 1$).} Here $h_0=-2P$ and the multiplier costs at most $\max(P,q)/4$. Term-by-term verification of $p_5(t)$ confirms that every monomial $c^jR^k$ in the coefficient of $t^{5-i}$ ($0\le i\le 5$) satisfies
\[
  j\le 2i, \qquad j+k\le 2+3i, \qquad 2j+k\le 2+3i.
\]
Thus $jq+kP\le (2+3i)P$ when $q\le 2P$, and $jq+kP\le (2+3i)P+2i(q-2P)$ when $q>2P$; dividing by the leading $t$-coefficient (pole order $2P$) bounds every $t$-root pole order by $m_0=\max(3P,2q-P)$. If $m>m_0$, then $P<m/3$, $q<(m+P)/2<2m/3$, $m\ge 4$, and~\eqref{eq:val-contact} gives $L_\nu\ge -P-q+3m/2+P=3m/2-q$, leaving margin $\ge 3m/2-q-\max(P,q)/4-1\ge 3m/2-2m/3-m/6-1=2m/3-1\ge m/100$.

Assume now $m\le m_0$, so $h_0+k_1\ge -2P-m_0$. Evaluating the six factors $f_i$ along $R=h^r$, $c=xh^s$ at infinity yields the complete pole-order table of all $12$ roots $\beta$ (Table~\ref{tab:inf-poles}).

\begin{table}[htbp]
\centering
\caption{Exact infinity pole orders ($\alpha=\text{pole order}/P$ for $P=-\nu(R)$), leading coefficients, and weights of all $12$ $c$-roots $\beta$ of $\disc_t(p_5)$, grouped by leading coefficient ($f_3$ and $f_4$ each contribute weight~$2$ at $-1/110592$).}
\label{tab:inf-poles}
\begin{tabular}{@{}llr@{}}
\toprule
$\alpha=\text{pole order}/P$ & Leading coefficients in $c/R^\alpha$ & Weights (sum $=37$) \\
\midrule
$2$ & $-1/110592,\; -1/131072,\; -1/98304$ & $2+2,\; 2,\; 3$ \\
$1$ & $-1/9,\; 1/16,\; -1/384$ & $4,\; 5,\; 6$ \\
$1/2$ & roots of $27x^2-4=0$ & $2,\; 2$ \\
$1/3$ & roots of $x^3+27=0$ & $3,\; 3,\; 3$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{itemize}
\item \emph{$q>2P$:} $D_*=-37q$, $b=-q$, $m_0=2q-P$, so~\eqref{eq:val-disc} gives $L_\nu\ge -P-q+37q/12-(P+2q)/6=7q/4-7P/6$. Subtracting $q/4$ leaves $3q/2-7P/6-1\ge (2q-P)/100$ for all integer $P\ge 1,q\ge 2P+1$.
\item \emph{$P<q\le 2P$:} $m_0=3P$ and before extra contact at $q=2P$, $D_*=-18P-28q$, $b=-q$ (at $q=2P$, extra contact with an order-$2$ root raises $D_*$ at rate $\le 4<12$, so cannot decrease $b-D_*/12$). Thus~\eqref{eq:val-disc} gives $L_\nu\ge -P-q+(18P+28q)/12-5P/6=(4q-P)/3$. Subtracting $q/4$ leaves $\frac{13}{12}q-\frac{1}{3}P-1\ge 3P/100$ using integer $q\ge P+1$.
\item \emph{$q\le P$:} $m_0=3P$ and allowing $0$ as a center, start at $(b,D_*)=(-P,-46P)$. On any path following one of the separated order-$1$ roots from $b=-P$, the remaining cluster weight is at most~$6<12$, so $b-D_*/12$ increases monotonically; similarly on any path following an order-$1/2$ root from $b=-P/2$, the weight is at most~$2<12$. On the main path toward smaller pole orders, $(b,D_*)$ passes through the breakpoints $(-P,-46P)$, $(-P/2,-79P/2)$ (slope~$13$), and $(-P/3,-38P)$ (slope~$9$), after which weight is $\le 3<12$. The minimum of $-P+b-D_*/12-5P/6$ across these breakpoints is attained at $(-P/2,-79P/2)$, giving $L_\nu\ge 23P/24$. For $P\ge 2$, subtracting $P/4$ leaves $17P/24-1\ge 3P/100=m_0/100$.
\item \emph{$P=1, q=0$:} here $b\ge 0$ and $D_*=-38$, so~\eqref{eq:val-disc} gives $L_\nu\ge -1+38/12-5/6=4/3$, leaving $4/3-1/4-1=1/12>3/100$.
\item \emph{$P=q=1$:} if $c/R$ matches one of the three order-$1$ leading coefficients (all from linear factors $f_0,f_1,f_2$), then $b\ge 0$ by integrality, raising $L_\nu$ from its $b=-1$ bound $1$ by at least $1-6/12=1/2$, so $L_\nu\ge 3/2$. Otherwise $D_*=-46$ and~\eqref{eq:val-disc} gives $L_\nu\ge 1$. Suppose equality $L_\nu=1$ held. By Lemma~\ref{lem:val-bounds}, equality forces $k_1=-3$, $k_3=k_4=k_5$, and equality of all pairwise distances. Writing $x=c/R$ (a unit), the top infinity faces of $\Delta$ at $t=yR^3$ and $t=yR$ are $y^3(14155776y-1)$ and $-y(128x^2+y)^2$, while the $d$-root also has ratio $-128x^2$. Thus one root has pole order~$3$, three have pole order~$1$ with identical nonzero ratio $-128x^2$, and one has smaller pole order. Pairwise distance equality forces $k_2=-1$, whereupon $-46=D_{\min}=-16+2(-12-3+3k_3)$ forces $k_3=k_4=k_5=0$. These three must be the equal-ratio group (by strict improvement of their pairwise distances over $-1$), so $\nu(d)=-1$, $\nu(\Delta)=-5$, and $t+128c^2/R$ is bounded.

Substituting $t=-128c^2/R+O(1)$ into~\eqref{eq:F-expanded} cancels the pole of order~$2$ in the $U^3$-coefficient; every nonleading coefficient of $F$ has pole order $\le 1$, and under $R=H^2$, $U=zH$ the top face of $F$ is $z^5(z^2+x)$. Hence exactly two roots of $F$ have pole order $1/2$ (with distinct leading coefficients) and the other five are bounded. The $11$ pairs involving an unbounded root contribute $-11$ to $\nu(\disc_U F)=-1-2\cdot 5=-11$, forcing all five bounded roots to have distinct residues. Inertia therefore fixes the five bounded roots and swaps the two unbounded roots---a single transposition, excluded from $\Gamma$. Thus equality $L_\nu=1$ is impossible, so $L_\nu\ge 3/2$ by half-integrality, giving $L_\nu+\nu(f_2)/4-1\ge 3/2-1/4-1=1/4>3/100$.
\end{itemize}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:kodaira}(b)--(c)]
Sections~\ref{subsec:finite-centers}--\ref{subsec:poles} establish~\eqref{eq:threefold-margin} for every divisorial valuation $\nu$ on $\widetilde{X}$. Hence for every $n\ge 1$ and every triple $(i,j,k)\in\ZZ_{\ge 0}^3$ with $i+j+k\le\lfloor n/100\rfloor$, the rational section $R^ic^jt^k\Psi^{\otimes n}$ of $\omega_{\widetilde{X}}^{\otimes 4n}$ has $\ord_\nu\ge 4n(M/100)-(i+j+k)M\ge 0$ at every prime divisor of $\widetilde{X}$, and therefore extends to a global regular section in $H^0(\widetilde{X},\omega_{\widetilde{X}}^{\otimes 4n})$ by normality. Algebraic independence of $R,c,t$ yields $\dim H^0(\widetilde{X},\omega_{\widetilde{X}}^{\otimes 4n})\ge\binom{\lfloor n/100\rfloor+3}{3}\asymp n^3$, proving $\kappa(T/\Gamma)=3$ for $\Gamma\in\{1,C_7,D_7,F_{21}\}$.

Resolving the graph of the generically finite dominant rational map $Z\dashrightarrow T$ yields a generically finite separable morphism from a smooth projective model $\widetilde{Z}$ of $Z$ to a smooth projective model $\widetilde{T}$ of $T$. Pullback of top differential forms is regular and generically nonzero, giving an injection $H^0(\widetilde{T},\omega_{\widetilde{T}}^{\otimes m})\hookrightarrow H^0(\widetilde{Z},\omega_{\widetilde{Z}}^{\otimes m})$ for all $m\ge 1$, so $\kappa(Z)=3$. Finally, if a variety $V$ of general type were covered by a dominant family of rational or elliptic curves, slicing the parameter space would produce a generically finite dominant map from a fibered variety of the same dimension whose general fiber has genus $\le 1$; pulling back a big pluricanonical bundle would restrict to a divisor of positive degree on the general fiber, contradicting adjunction.
\end{proof}

\section{Spectral deformations and distance matrices}\label{sec:deform}

\subsection{Local and generic rigidity of \texorpdfstring{$(3,3,1)$}{(3,3,1)} spectral perturbations}\label{subsec:rigidity}

\begin{proof}[Proof of Theorem~\ref{thm:deform}(a)]
At the smooth rational boundary point $H_Q\in Z(\QQ)$ (Proposition~\ref{prop:qpt}), set $P_-=(2I_7-H_Q)/5$ and $P_+=I_7-P_-$, and let $Y(v)$ be the matrix velocity for diagonal velocity $v=(v_1,\dots,v_7)$ in the \'etale coordinates of the signed witness space near $H_Q$. Any tangent vector to $Z$ satisfies $H_QY+YH_Q+Y=0$, which implies $P_-YP_-=0$ and $P_+YP_+=0$. Direct exact rank computation on the $8$ variables $(v_1,\dots,v_7,\mu)$ shows that the linear compression condition $P_-(Y-\mu I_7)P_-=0$ has rank~$4$, leaving a single normal direction modulo $T_{H_Q}Z$ represented at $\mu=1$ by
\[
  v = \Big(\frac{25}{32},\,\frac{25}{32},\,\frac{35}{16},\,\frac{5}{4},\,0,\,0,\,0\Big),
\]
while $P_+(Y-\mu I_7)P_+=0$ has rank~$5$ (leaving only $T_{H_Q}Z$). Evaluating the positive-block compression $P_+Y(v)P_+$ along this unique normal direction yields the exact characteristic polynomial
\[
  \det\!\big(XI_7 - P_+Y(v)P_+\big) = \frac{1}{1024}\,X^3(4X-1)^2(64X^2-96X-655),
\]
so the characteristic polynomial on the four-dimensional image $\operatorname{im}(P_+)$ is $\frac{1}{1024}(4X-1)^2(64X^2-96X-655)$, with eigenvalue multiplicities $(2,1,1)$---in particular, no triple eigenvalue.

Suppose now that $H_Q$ lay in the closure of the constructible locus $\mathcal{L}_{3,3,1}$ of diagonalizable witness frames with eigenspace dimensions $(3,3,1)$ (defined over $\CC$ by adjoining distinct eigenvalues $\alpha,\beta,\gamma$ and imposing $\rank(H-\alpha I)=4$, $\rank(H-\beta I)=4$, $\rank(H-\gamma I)=6$; over $\RR$ symmetric matrices are automatically diagonalizable). Slicing by a curve through $H_Q$ with generic point in $\mathcal{L}_{3,3,1}$ and normalizing (or applying semialgebraic curve selection over $\RR$) yields an analytic arc $H(\varepsilon)=H_Q+\cdots$ departing from $Z$ at some finite order $m\ge 1$. Near $H_Q$, the negative eigenspace cluster has dimension~$3$ and the positive cluster has dimension~$4$, so the $(3,3,1)$ partition must keep the negative cluster as a single triple eigenvalue and split the positive cluster into multiplicities $(3,1)$.

Let $\mathcal{W}_{\mathrm{sm}}\subset\mathcal{W}$ be the smooth open subset of signed witness frames with all off-diagonal entries nonzero (containing $H_Q$). In local analytic coordinates straightening the smooth threefold $Z_{\mathrm{sm}}\cap\mathcal{W}_{\mathrm{sm}}$ inside $\mathcal{W}_{\mathrm{sm}}$, let $\widetilde{H}(\varepsilon)\in Z$ be the projection of $H(\varepsilon)$ onto $Z$ with identical tangential coordinates. Then $H(\varepsilon)-\widetilde{H}(\varepsilon)=\varepsilon^m Y + O(\varepsilon^{m+1})$ for a nonzero normal velocity $Y=Y(v)\notin T_{H_Q}Z$. For each separated cluster ($\lambda=-3$ on the negative cluster, $\lambda=2$ on the positive cluster), let $P_\lambda(\varepsilon)$ and $\widetilde{P}_\lambda(\varepsilon)$ be the analytic spectral projectors of $H(\varepsilon)$ and $\widetilde{H}(\varepsilon)$, respectively (both reducing to $P_\pm$ at $\varepsilon=0$). By the resolvent identity, $P_\lambda-\widetilde{P}_\lambda=O(\varepsilon^m)$. Because $\widetilde{P}_\lambda(\widetilde{H}-\lambda I_7)=0=(\widetilde{H}-\lambda I_7)\widetilde{P}_\lambda$, sandwiching $\widetilde{H}-\lambda I_7$ between $P_\lambda$'s annihilates all $\widetilde{P}_\lambda$ terms and leaves
\[
  P_\lambda(\widetilde{H}-\lambda I_7)P_\lambda = (P_\lambda-\widetilde{P}_\lambda)(\widetilde{H}-\lambda I_7)(P_\lambda-\widetilde{P}_\lambda) = O(\varepsilon^{2m}).
\]
Consequently,
\[
  P_\lambda(\varepsilon)\big(H(\varepsilon)-\lambda I_7\big)P_\lambda(\varepsilon)
  = \varepsilon^m P_\lambda(0)\,Y\,P_\lambda(0) + O(\varepsilon^{m+1}).
\]
Dividing by $\varepsilon^m$ and restricting to $\operatorname{im}(P_\lambda(\varepsilon))$ (fixing any analytic basis of $\operatorname{im}(P_\lambda(\varepsilon))$), the leading negative block $P_-YP_-|_{\operatorname{im}(P_-)}$ must be scalar (forcing $Y$ into the unique normal line above), while the leading positive block $P_+YP_+|_{\operatorname{im}(P_+)}$ must have a root of multiplicity $\ge 3$ in its degree-$4$ characteristic polynomial (a closed condition on coefficients), contradicting the $(2,1,1)$ factorization above.

On the smooth open $U_{\mathrm{sm}}=Z_{\mathrm{sm}}\cap\mathcal{W}_{\mathrm{sm}}$, both compressions $P_\pm Y P_\pm$ descend to the projectivized normal bundle $\PP(N_{U_{\mathrm{sm}}/\mathcal{W}_{\mathrm{sm}}})$ because they annihilate tangents to $U_{\mathrm{sm}}$. Scalarity of the negative compression and presence of a triple eigenvalue in the four-dimensional characteristic polynomial of the positive compression cut out a closed incidence subvariety of $\PP(N_{U_{\mathrm{sm}}/\mathcal{W}_{\mathrm{sm}}})$ whose projection to $U_{\mathrm{sm}}$ is closed by projectivity and misses $H_Q$. Hence $(3,3,1)$ perturbations are locally rigid along a nonempty Zariski-open neighborhood of $H_Q$ in $Z_{\mathrm{sm}}$.
\end{proof}

\begin{remark}
Even on a hypothetical disjoint $(3,3,1)$ component whose eigenvalues have multiplicities $\alpha^{(3)}$, $\beta^{(3)}$, $\gamma^{(1)}$ (with $\sigma=\alpha+\beta$ and $\pi=\alpha\beta$), the trace of the second compound matrix gives $-21=3(\sigma^2+\pi+\gamma\sigma)$, while the rank-$1$ matrix $H^2-\sigma H+\pi I_7$ (rational for a rational witness since $\gamma$ and $\{\alpha,\beta\}$ are Galois invariant) has diagonal entries $6+\pi+(2\sigma+\gamma)a_i$, forcing all nonzero values of these diagonal entries to lie in a single rational square class.
\end{remark}

\subsection{Rank-\texorpdfstring{$5$}{5} extension chart and transverse positive real branch}\label{subsec:rank5}

\begin{proof}[Proof of Theorem~\ref{thm:deform}(b)]
\emph{Generic rank-$5$ chart.} Following the small-frame setting and one-column degree bound of \cite{rStation120}, consider an invertible principal $5\times 5$ block $G$ with distinct nonzero diagonals $a_1,\dots,a_5$. A sixth or seventh vertex with diagonal $X$ and connecting column $w$ satisfies $w_i^2=1+a_iX$ ($1\le i\le 5$) and the rank-$5$ Schur-complement equation $w^TG^{-1}w=X$. Quotienting the connected degree-$32$ multiquadratic cover by simultaneous negation $w\mapsto -w$ yields a degree-$16$ cover $C_G\to\PP^1_X$ unramified at $\infty$ (since infinity inertia is simultaneous negation) and branched with index~$2$ at the five roots $-1/a_i$ ($8$ ramified points each), giving $2g(C_G)-2=-32+40=8$, i.e., $g(C_G)=5$. On $C_G$, products $w_iw_j$ have at most simple poles at $\infty$, so $w^TG^{-1}w-X$ is a section of the pullback of $\mathcal{O}_{\PP^1}(1)$ of degree~$16$ (nonzero because the off-diagonal pair characters are independent and $G^{-1}$ cannot be diagonal). A rank-$5$ completion of order~$7$ requires two finite zeros $(X,w)$ and $(X',w')$ of this degree-$16$ section also satisfying the cross equation $(w^TG^{-1}w')^2=1+XX'$ together with the distinctness and nonvanishing filters.

To prove a generic invertible signed $5$-block admits no such completion, work over the larger irreducible base of all invertible signed $5$-blocks (allowing repeated or zero diagonals, irreducible because the $10$ irreducible polynomials $1+a_ia_j$ have independent square classes over $\QQ(a_1,\dots,a_5)$ and the monic square-root algebra is free over the diagonal ring) and homogenize the two-column incidence in $\PP(1^5,1,2)\times\PP(1^5,1,2)$ (weights $1,1,2$ on $w_i,T,X$) via $w_i^2=T^2+a_iX$, $w^TG^{-1}w=X$ (and primed copies), and $(w^TG^{-1}w')^2=T^2(T')^2+XX'$. Projection of this closed projectivized incidence to the base is proper, and the genuine affine completion locus is contained in its closed image. Specializing to $G=J_5-I_5$ (all $a_i=0$, $G^{-1}=\frac{1}{4}J_5-I_5$), $T=0$ forces $w=0$ and $X=0$ (impossible in weighted projective space), so no solution hides at infinity; at $T=T'=1$, up to negation let $0\le i\le j\le 2$ count minus signs in $w,w'\in\{\pm 1\}^5$ and $0\le k\le i$ their overlap. Direct evaluation across all $10$ feasible types $(i,j,k)$ gives $(w^TG^{-1}w')^2-1-XX'\in\{-1,3,5,-7,-1,-11,-9,-13,-23,-1\}$, never zero. Hence the proper closed image misses $J_5-I_5$, proving that the affine completion locus lies in a proper closed subset of the invertible signed $5$-block space.

\emph{Transverse $4$-dimensional positive real branch.} While \cite{rStation171} constructed real rank-$5$ witness frames of both inertias, we exhibit an explicit smooth four-dimensional real germ of positive distinct entries accumulating at an algebraic boundary frame. Let $p_*=4+\sqrt{13}$ (so $p_*^2-8p_*+3=0$, $7<p_*<8$), set $K=\QQ(\sqrt{13})$, and define
\[
  a = \frac{p_*-p_*^{-1}}{2}, \quad b=\frac{3}{4}, \quad r_a=\frac{p_*+p_*^{-1}}{2}, \quad r_b=\frac{5}{4}, \quad r=\sqrt{\frac{p_*}{2}}.
\]
Construct the symmetric $7\times 7$ block matrix $K_7$ with diagonal $(a,a,a,b,b,b,1)\in K^7$: within-triple blocks $p_*I_3-r_aJ_3$ and $2I_3-r_bJ_3$, cross block $r(2I_3-J_3)$, and seventh column $(\sqrt{1+a}\,\one_3^T,\,\sqrt{1+b}\,\one_3^T,\,1)^T$. Since $\sqrt{1+b}=\sqrt{7}/2\notin K$ and the norms $N_{K/\QQ}(p_*/2)=3/4$ and $N_{K/\QQ}(1+a)=-1/3$ are nonsquares in $\QQ$, the off-diagonal entries of $K_7$ lie in the explicit multiquadratic extension $K(\sqrt{p_*/2},\sqrt{1+a},\sqrt{7})$ (not in $K$). Reduction modulo $p_*^2-8p_*+3$ and $2r^2-p_*$ verifies all $21$ equations~\eqref{eq:minor-cond}. On the two copies of $\one_3^\perp$, $K_7$ acts as the rank-$1$ positive-trace block $\bigl(\begin{smallmatrix}p_*&2r\\2r&2\end{smallmatrix}\bigr)$, giving a $2$-dimensional kernel spanned by $(u,-\frac{p_*}{2r}u,0)$ ($\sum_{i=1}^3 u_i=0$) and two positive eigenvalues. On the two constant triple vectors, the $2\times 2$ block has negative first pivot $a-2r_a<0$ and positive determinant $(a-2r_a)(b-2r_b)-r^2=3(p_*^2+7)/(8p_*)>0$, hence is negative definite; bordering by the positive seventh diagonal yields positive Schur complement, proving exact inertia $(3,2,2)$ (rank~$5$).

Differentiating the edge equations along diagonal velocities $(da_1,\allowbreak da_2,\allowbreak da_3,\allowbreak db_1,\allowbreak db_2,\allowbreak db_3,\allowbreak da_7)$ and compressing $Y(v)$ to the $2$-dimensional kernel (which equals the derivative of the $2\times 2$ Schur complement in a kernel-adapted basis) yields the quadratic form
\[
  \sum_{i=1}^3 (g_1\,da_i + g_2\,db_i)\,u_i^2, \qquad
  g_1 = \frac{p_*^2-3}{2(p_*^2+1)} > 0, \qquad g_2 = -\frac{p_*^2-5}{5p_*} < 0.
\]
Because $u_3^2=(u_1+u_2)^2$, the three forms $u_1^2,u_2^2,u_3^2$ span the full $3$-dimensional space of quadratic forms on the $2$-dimensional kernel. Hence the derivative of the rank-$5$ Schur complement has full rank~$3$, so by the implicit function theorem the rank-$5$ stratum is locally a smooth $4$-dimensional real manifold near $K_7$ with constant inertia $(3,2,2)$. Choosing three distinct velocities $da_1,da_2,da_3$ forces three distinct velocities $db_i=-(g_1/g_2)da_i$ along the tangent space; since $b=3/4<1<a$, small nonzero displacements yield a nonempty open locus of distinct positive real entries accumulating at $K_7$ inside this four-dimensional real germ.
\end{proof}

\subsection{Euclidean squared-distance rank obstruction}\label{subsec:distance}

Motivated by Kreisel and Kurz's construction of integral rational-distance heptagons in general position \cite{KreiselKurz2008} (and complementary to \cite{rStation37}, which studies signed entrywise square-root matrices of the zero-diagonal matrix over $\QQ_2$ rather than the weighted squared matrix), we conclude with an unconditional obstruction to realizing $1+a_ja_k$ directly as conformally weighted squared Euclidean or spherical chord distances.

\begin{proof}[Proof of Theorem~\ref{thm:deform}(c)]
Put $\mathsf{U}=[\one,\,a]\in\RR^{n\times 2}$, $D=\diag(1+a_1^2,\dots,1+a_n^2)$, and $C=\diag(c_1^2,\dots,c_n^2)$. Then $M^{(c)}=C M C$, where $M=\mathsf{U}\mathsf{U}^T-D$ has entries $(1-\delta_{jk})(1+a_ja_k)$. Since $C$ and $D$ are invertible over $\RR$, the linear maps $v\mapsto \mathsf{U}^Tv$ and $w\mapsto D^{-1}\mathsf{U}w$ are inverse isomorphisms between $\ker M$ and $\ker(I_2-\mathsf{U}^TD^{-1}\mathsf{U})$ (valid even when $\rank \mathsf{U}=1$). Writing $\Sigma_r=\sum_{j=1}^n a_j^r/(1+a_j^2)$ ($r=0,1,2$), we have
\[
  \tr(I_2 - \mathsf{U}^TD^{-1}\mathsf{U}) = 2 - (\Sigma_0+\Sigma_2) = 2 - \sum_{j=1}^n \frac{1+a_j^2}{1+a_j^2} = 2 - n \ne 0 \qquad (n\ge 3).
\]
Thus $I_2-\mathsf{U}^TD^{-1}\mathsf{U}\ne 0$, so $\dim\ker M^{(c)}=\dim\ker(I_2-\mathsf{U}^TD^{-1}\mathsf{U})\le 1$ and $\rank M^{(c)}\ge n-1$. (Both ranks $n-1$ and $n$ are attained, for instance at $a=(1,\dots,1,-1)$ and $a=0$.) By Schur's determinant lemma applied to $M=\mathsf{U}\mathsf{U}^T-D$,
\[
  \det M = (-1)^n\det(D)\,\det(I_2-\mathsf{U}^TD^{-1}\mathsf{U}) = (-1)^n\prod_{j=1}^n(1+a_j^2)\big((1-\Sigma_0)(1-\Sigma_2)-\Sigma_1^2\big).
\]
Setting $a_j=\tan\phi_j$ gives $\Sigma_0+\Sigma_2=n$ and $\Sigma_0-\Sigma_2+2\iu\Sigma_1=\sum_{j=1}^n e^{2\iu\phi_j}$, whence
\[
  4\big((1-\Sigma_0)(1-\Sigma_2)-\Sigma_1^2\big) = (\Sigma_0+\Sigma_2-2)^2 - (\Sigma_0-\Sigma_2)^2 - 4\Sigma_1^2 = (n-2)^2 - \left|\sum_{j=1}^n e^{2\iu\phi_j}\right|^2,
\]
and multiplying by $\det(C)^2=\prod_{j=1}^n c_j^4$ yields the displayed determinant formula.

Finally, for points $x_1,\dots,x_n\in\RR^d$ with row matrix $X\in\RR^{n\times d}$ and $s_j=\|x_j\|^2$, the squared Euclidean distance matrix $s\one^T+\one s^T-2XX^T$ has rank at most $\min(n,d+2)$ (indeed, working in the affine span of dimension $r\ge 1$, independent columns $[\one,X,s]$ carry a nonsingular representing form of rank $r+2$, while linear dependence of $s$ places the points on a sphere of positive radius where centering leaves $[\one,X]$ with a nonsingular form of rank $r+1$). For points on $S^d\subset\RR^{d+1}$, centering the sphere makes $s$ constant, giving rank $\le d+2$ as well (specifically $\le 3$ on $S^1$, $\le 4$ in $\RR^2$ or on $S^2$, and $\le 5$ in $\RR^3$ or on $S^3$). Comparing against $\rank M^{(c)}\ge n-1$ yields the stated cutoffs $n\ge 5$, $n\ge 6$, and $n\ge 7$.
\end{proof}

\section{Exact symbolic verification and reproducibility}\label{sec:verify}

The finite algebraic certificates, polynomial factorizations, residue-field cluster decompositions, Puiseux contact faces, affine valuation slack bounds, cycle-type Riemann--Hurwitz counts, Gr\"obner basis, and matrix identities cited in Sections~\ref{sec:spectral}--\ref{sec:deform} are recomputed by the standalone Python/SymPy script \texttt{verify\_paper.py} (with one recorded execution log \texttt{verify\_paper.log}). All geometric, arithmetic, and all-valuations deductions are proved in the text. The script uses exact SymPy rational and algebraic-number expressions (containing no Python floating-point literals, with its zero-testing helper checking \texttt{not expr.has(sympy.Float)}), depends only on the Python~3 standard library and SymPy (tested on Python~3.13 with SymPy~1.14), requires no external data files, refuses to run with assertions disabled (\texttt{-O}), and exits with status~$0$, empty standard error, and terminal line \texttt{PASS} when invoked from the companion directory via
\begin{center}
  \texttt{python3 -B verify\_paper.py}
\end{center}
Specifically, \texttt{verify\_paper.py} checks:
\begin{enumerate}
\item The rational two-eigenvalue spectrum table ($4\le n\le 10$), uncentered and centered Johnson-scheme Pl\"ucker identities ($\rank A=15$, $B_*A=6\one$, $B_*J_*=0$, $\rank J_*=14$, $J_*J_*^TJ_*=75J_*$), Schur-inertia identities ($v^TT'v=25/8$ and the $D_7=0$ pivot), sign-dependent $\det H_3/\det H_4$ counterexamples on $\{1,3,8,120\}$, and exact non-regularity certificates at $\Qpt$ ($R_4=21/16$, $R_5=231/64$, $\det H_4=8$).
\item The master identity~\eqref{eq:master-polys}, elementary symmetric matching, AM--GM endpoint arithmetic for $R<6144$, signed principal-triple Schur quartic reconstruction~\eqref{eq:schur-master}, square-class identities~\eqref{eq:sqclass-idents} (including $\Res_U(F,A_R)=2f_3^2$), the example fibers $(-40,80,-256)$, $(-40,256,512)$, $(0,1,512)$, $(0,256,-256)$, and $(-28,224/5,512)$, conic homogenization, elliptic $2$-descent algebraic identities, and the explicit $(c,t)$ lifts and $S_4$ quartics of Example~\ref{ex:triple-lift}.
\item Conic reduction modulo $7x^2-3(y^2+yz+z^2)$ at $\Qpt$, the normalized $S_0$ slice (including the rational parameter $c=-122/3+80s^2$ and $z=sX$), the $9$-quadric reduced grevlex Gr\"obner basis and hexagonal toric parametrization of the smooth degree-$6$ del~Pezzo projectivized tangent cone at $P_0$, and the initial splitting forms (including the exact $4\times 3$ matrix $W$ at $P_0$).
\item Branch, square-class, and cycle data used to determine $S_6,S_7,W(D_7)$ monodromy, subgroup cycle-type Riemann--Hurwitz counts for Table~\ref{tab:rh-table}, binary quartic invariants of the genus-$4$ pairing fibration, and the exceptional specializations of Section~\ref{subsec:pencils} (including the linear squarefree specialization at $(c,t,R)=(0,0,6400)$).
\item Direct computation and factorization of $\disc_t(p_4)$ and $\disc_t(p_5)$, exhaustive residue-field cluster decompositions across all critical algebraic fibers of $R$ (Table~\ref{tab:clusters}), finite and infinity Puiseux faces (Table~\ref{tab:inf-poles}), the double $t$-slope next face at $(6144,-170/3)$, and positivity of the affine slack inequalities tested in Sections~\ref{subsec:surface-proof}--\ref{subsec:poles}.
\item The $(3,3,1)$ normal compression characteristic polynomial at $\Qpt$, all $10$ ordered sign-intersection failures at $G=J_5-I_5$, exact kernel, signature, field-norm ($\sqrt{7}\notin K$, $N_{K/\QQ}(p_*/2)=3/4$, $N_{K/\QQ}(1+a)=-1/3$), and normal-derivative identities modulo $p_*^2-8p_*+3$ for the rank-$5$ real germ, and finite-order unweighted and weighted distance-matrix determinant and rank examples.
\end{enumerate}

\bibliographystyle{plainnat}
\bibliography{refs}
\end{document}